%% file: main.tex
\documentclass[11pt,letterpaper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdfglyphtounicode
  \InputIfFileExists{glyphtounicode-cmr.tex}{}{}
\fi
\usepackage{amsmath,amssymb,amsthm,mathtools}
\allowdisplaybreaks[2]
\usepackage{enumitem,booktabs,array,needspace}
\setlist[enumerate]{leftmargin=2.1em,label=\textup{(\roman*)}}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{ink}{rgb}{0.08,0.20,0.44}
\definecolor{claret}{rgb}{0.52,0.10,0.11}
\definecolor{pine}{rgb}{0.06,0.37,0.26}
\usepackage[
  hypertexnames=false,colorlinks=true,linkcolor=claret,citecolor=pine,urlcolor=ink,
  bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1,
  pdftitle={A Cycle Formula for Riemann-Roch in Synthetic Arithmetic Cohomology},
  pdfauthor={Kun He and Wenjie Jian},
  pdfsubject={Euler characteristics, spectral stability, and cohomology on bipartite graphs},
  pdfkeywords={Riemann-Roch, Artin zeros, cycle covers, stable polynomials, matroids}
]{hyperref}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\usepackage{thmtools,thm-restate}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\HH}{\mathbb H}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathcal F}
\newcommand{\E}{\mathcal E}
\newcommand{\RR}{\mathcal R}

\newcommand{\HS}{\mathrm{HS}}
\newcommand{\op}{\mathrm{op}}
\DeclareRobustCommand{\Sone}{\hyperlink{cite.sac}{\textup{S1}}}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\mass}{mass}

\DeclareMathOperator{\Pf}{Pf}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\dist}{dist}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\dt}{\,dt}
\newcommand{\dg}{\,dg}
\renewcommand{\emptyset}{\varnothing}
\title{A Cycle Formula for Riemann--Roch in\\ Synthetic Arithmetic Cohomology}
\author{Kun He\thanks{Renmin University of China. \href{mailto:hekun2023@ruc.edu.cn}{\texttt{hekun2023@ruc.edu.cn}}.}
\and Wenjie Jian\thanks{Beijing Institute of Technology. \href{mailto:1120233310@bit.edu.cn}{\texttt{1120233310@bit.edu.cn}}.}}
\date{\vspace{-1.6em}}

\begin{document}
\maketitle
\vspace{-0.6em}
\begin{abstract}
For a divisor in synthetic arithmetic cohomology, the forest formula of OpenAI expresses the Euler characteristic as a weighted sum over matchings.
Already on a triangle, differences in the pole widths leave an undetermined constant.
We compute this constant and prove a Riemann--Roch formula for every finite graph in a frame with real widths.
Each simple cycle contributes the negative cross term in the energy of the sum of a path convolution and the closing seam.
We derive the formula by comparing quotients of sections at a common twist and using positive interpolation at Artin zeros to turn a one-sided inequality into an identity.
The resulting polynomial is real stable in the adjusted widths and satisfies sharp bounds on all power sums of its diagonal roots.
For balanced bipartite graphs at zero width, a nonnegative sum over minors gives the middle cohomology length and yields a matroid rank criterion for vanishing when length is faithful.
\end{abstract}
\input{sections/01-introduction}
\input{sections/02-frames}
\input{sections/03-reduction}
\input{sections/04-comparison}
\input{sections/05-interpolation}
\input{sections/06-stability}
\input{sections/07-rank}
\input{sections/08-extrema}
\input{sections/09-conclusion}
\appendix
\input{sections/a-forest}
\clearpage
\begingroup
\small
\raggedright
\bibliographystyle{alpha}
\bibliography{refs}
\endgroup
\end{document}

%% file: sections/01-introduction.tex
\section{Introduction}\label{sec:intro}

What does a triangle contribute to an arithmetic Euler characteristic?
In synthetic arithmetic cohomology~\cite{sac}, a divisor has a pole on each axis and a signed \emph{seam} on each pair of axes.
Draw an edge for each seam of positive energy, computed from its Fourier matrices at Artin zeros.
On a forest, OpenAI's formula sums over matchings, weighting matched edges by negative energies and uncovered vertices by adjusted pole widths.

We write \Sone{} for the December 25, 2026 edition of \cite{sac}.
Its Theorem~13.17 proves the forest formula.
The discussion after Theorem~2.8 and at the end of \Sone, \S13.9, pp.~111--112, asks what replaces it on a cycle.
On a triangle, write $p,q,r$ for the signed thicknesses \emph{added} on $12,23,13$, in those orientations.
Let $w_i$ denote the adjusted widths and $E$ the energy.
The matching sum is
\[
 m=w_1w_2w_3-E(p)w_3-E(q)w_1-E(r)w_2 .
\]
A difference in the first pole deletes vertex $1$, leaving the known one-edge answer.
Together the three unary differences determine all terms involving a width.
They leave the constant unknown.
At unit energies and zero widths the matching sum is zero.
Another expression that works on forests, the determinant with widths on the diagonal and positive square roots of energies off it, gives two.

Let $p*q$ be the convolution of the successive seams and $B(f,h)=E(f+h)-E(f)-E(h)$.
For the arithmetic system of \Sone, Theorem~2.8, we obtain
\begin{equation}\label{eq:triangle}
             \chi=m-B(p*q,r).
\end{equation}
Thus the ambiguity concerns data already present on the edges.
The energies record the sizes of three families of matrices.
The last term pairs a product of two matrices with the third, at the \emph{same} representation and zero.
For the unit energies and zero widths above, the possible answers fill $[-2,2]$.
Both proposed numbers occur, and neither is determined by the energies.

\subsection{The graph formula}

Here is the general result. We give the analytic conventions and the frame axioms used in the proof in \Cref{sec:frames}.
Fix a finite nonempty vertex set $V$ of size $n$.
Choose a common finite Galois level with group $G$.
A thickness $p_{ij}$ from $i$ to $j$ is a smooth real function on $\R\times G$ whose balanced function $e^{t/2}p_{ij}(t,g)$ and all its time derivatives decay exponentially at some common rate greater than $1/2$.
We take uniform probability measure on $G$.
If $p$ is read in reverse, it becomes $\check p(t,g)=e^{-t}p(-t,g^{-1})$.
Its masses at the first and second endpoints are, respectively,
\[
 \mu(p)=\int p(t,g)\dt\dg,\qquad
 \nu(p)=\int e^t p(t,g)\dt\dg .
\]
The adjusted width $w_i$ is the unary pole mass plus the sum of the incident masses in $i$-units.

For an irreducible unitary type $\rho$ of $G$ and a zero $1/2+i\gamma$ of its completed Artin function, let $u=(\rho,\gamma)$ and let $m_u$ be the order of the zero.
All sums over $u$ use distinct such pairs.
Write
\begin{equation}\label{eq:spectrum}
 A_{ij}(u)=\alpha(p_{ij})_u
     =\int e^{(1/2+i\gamma)t}p_{ij}(t,g)\rho(g)^{-1}\dt\dg,
 \qquad E_{ij}=\frac12\sum_u m_u\norm{A_{ij}(u)}_{\HS}^2 .
\end{equation}
The family $\alpha(p)$ is the \emph{packet} of $p$.
We have $A_{ji}=A_{ij}^*$.
For an undirected simple cycle $C=(i_1,\ldots,i_k)$, $k\ge3$, set
\begin{equation}\label{eq:cycle}
 b(C)=-\sum_u m_u\re\tr\!\left(
       A_{i_k i_1}(u) A_{i_{k-1} i_k}(u)\cdots A_{i_1 i_2}(u)\right).
\end{equation}
Cyclicity of trace and reversal by adjoints make this independent of the starting vertex and direction.
We use the word \emph{cover} for a partition into singletons, unordered pairs, and undirected simple cycles of length at least three, including the choice of a cyclic order up to reversal on each cycle block.
Give these blocks weights $w_i$, $-E_{ij}$, and $b(C)$, respectively.
Let $\F_U(w)$ be the sum of the products of block weights over covers of $U\subseteq V$, with $\F_\emptyset=1$.
All restrictions retain the original adjusted widths.
Write $\F=\F_V$.

\begin{restatable}[Graph Riemann--Roch]{theorem}{graphformula}\label{thm:main}
Let $\RR$ be a frame on individual divisors with real widths on $V$ in the sense of \Sone, Definition~11.7.
Suppose its sections at wide twists belong to a full abelian subcategory with exact inclusion and a finite nonnegative additive length $\ell$.
Let $\lambda$ be the section length on a rectangle with all widths one.
For every divisor $D$,
\begin{equation*}
       \chi(D):=\sum_{j=0}^n(-1)^j\ell H^j\RR(D)
                 =\lambda\,\F_V(w(D)).
\end{equation*}
In the arithmetic frame constructed in \Sone, Theorem~2.8, the normalization is $\lambda=1$.
\end{restatable}

These are the frame and length hypotheses of \Sone, Theorem~13.1, whose formula treats stars.
There is no restriction on the graph of $D$ in \Cref{thm:main}.
The arithmetic specialization follows from \Sone, Corollary~35.5 and the proof of Theorem~2.8 on p.~419.
There the section category embeds fully and exactly in its ind-category, its length is faithful, and the tensor product of the unit-width sections has length one.
For general frames we allow $\lambda=0$ and lengths that vanish on nonzero objects.
We make no uniform assertion for controlled families.

For a path $i_1\to\cdots\to i_k$ and a closing seam read from $i_1$ to $i_k$, the weight in \eqref{eq:cycle} is
\[
        -B(p_{i_1i_2}*\cdots*p_{i_{k-1}i_k},p_{i_1i_k}).
\]
Each undirected cycle occurs once.
A pair has weight $-E(p)$, half of $-B(p,p)$.
A null seam, meaning one with zero packet, contributes to neither a pair nor a cycle, but its two masses still enter the widths.
On four vertices at zero width the formula consists of three perfect matching terms and three four-cycle terms, with absent edges contributing zero.

\subsection{Consequences}

\paragraph{Stability and sharp comparisons.}
For fixed seams the width polynomial $\F$ is real stable, meaning it has real coefficients and does not vanish when every variable has positive imaginary part.
In particular, the roots $\xi_1,\ldots,\xi_n$ of $\F(t,\ldots,t)$ are real.
With $W_{ij}=\sqrt{E_{ij}}$ and $W_{ii}=0$, we prove
\[
   \left|\sum_{j=1}^n \xi_j^h\right|\le \tr W^h \qquad (h=1,2,\ldots).
\]
A single choice of seams attains every bound at once.
For $n\ge2$, equality at the two orders $n-1$ and $n$ already forces equality at every order.
On the region $\diag(w)-W\succeq0$, the minimum of $\F(w)$ at fixed energies and adjusted widths is $\det(\diag(w)-W)$.
The sign of $W$ matters on odd cycles.

\paragraph{From matchings to ranks.}
Suppose the graph is bipartite with parts $L,R$ of size $k$ and all widths zero.
Inertia confines cohomology to degree $k$.
For $I\subseteq L$ and $J\subseteq R$, take the matrix with block rows $j\in J$, block columns $i\in I$ and blocks $A_{ij}(u)$.
Put
\[
 r(I,J)=\frac12\sum_u m_u
       \rank_{\C}\big(A_{ij}(u)\big)_{j\in J,\,i\in I}.
\]
In the arithmetic system we prove
\begin{equation}\label{eq:criterion}
 H^k\RR(D)\ne0
 \quad\Longleftrightarrow\quad
 r(I,J)\ge |I|+|J|-k\quad\text{for every }I,J .
\end{equation}
The rank may be infinite.
The criterion is exact for the given packets, with no presumption that an infinite input admits a finite test for equality to zero.

The smallest example has two perfect matchings.
Use one conjugate pair of simple zeta zeros and put the four positive-frequency entries in the matrix
\begin{equation}\label{eq:four}
       T_\theta=\begin{pmatrix}1&1\\1&e^{i\theta}\end{pmatrix},
       \qquad
       \ell H^2\RR(D)=|\det T_\theta|^2=2-2\cos\theta .
\end{equation}
At $\theta=0$ the two matching terms cancel against the four-cycle and the complex is acyclic.
At $\theta=\pi$ the length is four.
The support graph and every energy are identical in the two cases.
We prove realizability in \Cref{sec:realization}.
The rank test extends to one independent half of zero width, with arbitrary widths and internal seams on its complement.

\subsection{Proof overview}\label{sec:overview}

\paragraph{Two quotients at the same twist.}
On the triangle, add compact nonnegative increments $a,b,c$ on $12,23,13$.
Suppose the time support of $c$ misses the sum of the other two time supports by a positive distance.
The threefold difference of $\chi$ is the Euler characteristic of an iterated cone.
At a sufficiently large final twist $D'$, its degree-zero term in cohomology is the space of sections modulo $I_a+I_b+I_c$, where $I_x$ is the image of sections from $D'-x$.
The two path cuts form a forest, so adding $c$ can introduce cohomology only one degree below zero.
This gives an upper bound by the length of the quotient.

A \emph{guard} is an increase that kills the induced map on the cohomology of a double cut.
For small pieces of $a,b$, the triangle rule supplies a guard $h$ on $13$.
The local propagation rule then supplies a unary guard $P$ on vertex $3$ for $h,c$.
They imply
\[
       I_P\subseteq I_h+I_c\subseteq I_a+I_b+I_c.
\]
Replacing $c$ by $P$ therefore enlarges the quotient.
The new cuts form a tree with one marked vertex, whose length is computable by a unary difference.
Integrating the local cost for the small pieces yields the upper bound
\[
 \Delta_a\Delta_b\Delta_c\chi
 \ \le\ \lambda\big(\mu(a*b)\nu(c)+\nu(a*b)\mu(c)-B(a*b,c)\big).
\]
The first two terms come from the differences of the three widths.
The convolution arises because the product of two relative labels is the endpoint label.
This comparison explains both the order of the matrices and the sign in \eqref{eq:triangle}.

\paragraph{Recovering equality.}
After subtracting the proposed answer, the double path difference of the error is nonincreasing under distant positive changes on the closing seam.
Positive interpolation realizes both signs of the current packet on a distant half-line.
Adding one representative or subtracting the other leads to a null closing seam, where the graph is simpler.
Because the comparison requires compact increments, we first truncate the representatives.
A squeeze by small effective corrections at fixed adjusted widths controls the discarded tails.
This avoids any continuity assumption on the frame.

\paragraph{More than one cycle.}
Select a spanning tree and one extra edge, keeping all other seams in the base divisor.
The mixed difference in these $n$ edges detects a unique cycle.
The attached trees force one endpoint mass per edge, starting at the leaves.
A cover containing any different cycle misses at least one of the selected variables.
The preceding argument eliminates the entire error by induction on the allowed edge set.
To justify the unary differences and disconnected case under induction, we also track axes carrying cuts and axes kept at large widths.
\Cref{sec:reduction,sec:comparison,sec:interpolation} give the reduction, comparison, and equality argument.
\Cref{app:forest} supplies the forest cases for these more general diagrams.

\subsection{Related work}

The complementary matching polynomial has the half-plane property by the Heilmann--Lieb theorem, in the convention of \cite[Theorem~10.1]{cosw} after rotating the vertex variables and removing a common phase.
The forest calculation in \Sone{} also follows a matching recurrence at the level of complexes.
In the arithmetic system, \Sone, Corollary~35.7, factors middle cohomology along components of the graph of edges used by perfect matchings.
The matrix test \eqref{eq:criterion} detects cancellation even inside such a component.

For finite spectra our cover expression is a $\tau$-determinant in the sense of Kassel and L\'evy~\cite[eq.~(1)]{kl20}, \cite[\S7.3.1]{kl22}.
For a single scalar channel of unit magnitudes, its diagonal specialization is the gain-graph expansion of Samanta and Kannan~\cite[Theorem~4.3]{sam}.
For several scalar channels it is the additive characteristic polynomial of Mohanty and O'Donnell~\cite[Definition~4.6 and Theorems~4.23, 4.25]{mo}, who give a walk formula for power sums and prove real-rootedness.
For ordinary complex blocks, the relation with the determinantal polynomials of Xu, Xu and Zhu~\cite[Definition~3.1, (3.16), Proposition~3.5]{xu} is made explicit in \Cref{sec:stability}.
The arithmetic spectrum also allows quaternionic blocks of odd multiplicity at the center.

The finite maximum-minor problem is a case of Schrijver's linking-system theorem~\cite[Theorem~2.5, pp.~43--45]{sch}.
For prescribed block counts over a field see also Tabatabaei Yazdi and Savari~\cite[Theorem~4]{sav}.
We give a proof over the quaternions and identify the nonnegative minor weights that occur in cohomology.
The arithmetic step underlying all these comparisons is the identification of the Euler characteristic with the cover expression, proved before we use any stability or rank theorem.

%% file: sections/02-frames.tex
\section{Seams, interpolation, and cuts}\label{sec:frames}

We record the input from \Sone{} in the form needed below.
All constructions use a finite number of axes.
Every finite collection of seams and unary poles can be read at one totally imaginary finite Galois level $F/\mathbb Q$.
Inflation preserves the two masses and the packet on the old types.
Indeed, averaging over the kernel of a quotient of Galois groups projects onto the kernel invariants.
For an irreducible type this projection is either zero or the identity, and in the latter case the Artin function is unchanged.

\subsection{Ordered products and decay}

Put $X=\R\times G$ with product $(t,g)(s,h)=(t+s,gh)$, measure $dx=dt\,dg$ and time coordinate $t_x$.
For absolute labels $x_i,x_j$, the seam argument is $x_ix_j^{-1}$.
Define
\[
     (p*q)(z)=\int_X p(x)q(x^{-1}z)\,dx,\qquad f_p(t,g)=e^{t/2}p(t,g).
\]
Then $f_{p*q}=f_p*f_q$.
If both balanced functions have decay rate $a>1/2$, their convolution and all its derivatives have any rate $a'$ with $1/2<a'<a$.
To see this, differentiate the second factor and absorb $e^{a'|t|}$ by the product of the weights at the two arguments.
The remaining first factor is integrable.
A change of variables $z=xy$ gives
\begin{equation}\label{eq:conv}
 \mu(p*q)=\mu(p)\mu(q),\qquad \nu(p*q)=\nu(p)\nu(q),\qquad
 \alpha(p*q)_u=\alpha(q)_u\alpha(p)_u .
\end{equation}
The last order follows from $\rho(gh)^{-1}=\rho(h)^{-1}\rho(g)^{-1}$.
The balanced function of $\check p$ is $f_p(x^{-1})$, giving the adjoint relation and exchanging the masses.

We use the completed functions with arithmetic Frobenius as in \cite[Theorem~1.1 and (2.1)]{artin} and \Sone, \S5.1.
At this level the spectral parameters are real, and the partners $(\rho,\gamma),(\bar\rho,-\gamma)$ have equal multiplicity.
Write $\mathcal P(f)$ for the Fourier matrices of a balanced test function $f$, so $\mathcal P(f_p)=\alpha(p)$.
For $a>0$ set
\[
 \norm f_{a,k}=\max_{0\le j\le k}\ \sup_{t,g} e^{a|t|}|\partial_t^j f(t,g)|.
\]
Decay at rate $a$ means finiteness for every $k$.
At fixed level, two integrations by parts give
$\norm{\mathcal P(f)_u}_{\HS}\le C_a(1+|\gamma|)^{-2}\norm f_{a,2}$.
By the unit-window zero count of \Sone, Lemma~5.1, the count with multiplicities is $O_F(\log(2+|\gamma|))$ in such a window.
Consequently
\begin{equation}\label{eq:l2}
 \norm{\mathcal P(f)}_2^2:=\sum_u m_u\norm{\mathcal P(f)_u}_{\HS}^2
       \le C_{F,a}\norm f_{a,2}^2 .
\end{equation}
For $k\ge2$ and matrix families $M_1,\ldots,M_k$ of compatible sizes,
\begin{equation}\label{eq:abs}
 \sum_u m_u|\tr(M_k(u)\cdots M_1(u))|\le \prod_{i=1}^k\norm{M_i}_2 .
\end{equation}
Indeed, use two Hilbert--Schmidt norms and operator norms for the remaining factors, bound the latter by Hilbert--Schmidt norms, then apply H\"older on the multiset of zeros and $\ell^2\subseteq\ell^k$.
This proves absolute convergence of every cycle weight.
Our $B$ is twice the real polarization in \Sone, Definition~5.2, and satisfies
\[
 B(p,q)=\sum_u m_u\re\tr\big(\alpha(p)_u\alpha(q)_u^*\big),
\]
which together with \eqref{eq:conv} proves the convolution interpretation of \eqref{eq:cycle}.

\subsection{The two uses of positive interpolation}\label{sec:inputs}

Fix $0<\eta<1/2$.
A \emph{representative} of a packet is any real smooth $f$ of decay $\eta$ with that packet $\mathcal P(f)$.
It need not be the balanced function of the seam on the divisor.
A seam is effective if its thickness is nonnegative.
We use two consequences of \Sone, Theorem~5.13, based on \cite[Corollary~6.5]{artin}.

\begin{lemma}\label{lem:represent}
At a fixed level the following statements hold.
\begin{enumerate}
\item A finite list of packets with representatives can be realized by effective seams supported to the right of any prescribed time, at mutually positive distances.
One may instead choose the left side.
\item For any representative $f$ there are effective seams $s^+,s^-$ with packets $\mathcal P(f),-\mathcal P(f)$, respectively, such that all four endpoint masses are at most $C\norm f_{\eta,k}$.
The constants $C,k$ depend only on the level and $\eta$.
\end{enumerate}
\end{lemma}
\begin{proof}
For the first assertion use the separated closed sets with room for interpolation in \Sone, Definitions~5.12 and Theorem~5.13.
Concretely, on the chosen side of a center distribute the intervals of distances $[4^j,2\cdot4^j]$, $j\ge0$, cyclically among the inputs.
Each set contains intervals of every length $L\ge1$ within distance $O(L)$ of the center, with constant depending on the number of inputs.
Interpolate with output decay one, then multiply by $e^{-t/2}$.
For the second assertion take center zero and interpolate $f$ and $-f$ separately on a half-line with endpoint zero.
The output before multiplication is bounded by $C'\norm f_{\eta,k}e^{-|t|}$.
Both mass estimates follow by integration against $e^{\pm t/2}$.
\end{proof}

Two disjoint effective null seams, each a sum of effective seams of packets $\alpha(p)$ and $-\alpha(p)$, form a \emph{switch pair}.
The two masses of their sum form an \emph{allowance} $(a_i,a_j)$ for $p$ (\Sone, Definition~11.2).
Here disjoint means nowhere simultaneously positive.
Allowances depend only on the packet.
We will use three facts.
A null seam admits $(0,0)$.
For any representative $f$ one allowance satisfies
\begin{equation}\label{eq:allow}
                   \max(a_i,a_j)\le C\norm f_{\eta,k}
\end{equation}
by \Sone, Lemma~13.9, (13.5), using opposite half-lines for the two sums.
Finally, either entry can be made arbitrarily small at finite cost to the other.
For example, interpolate the four signed inputs on disjoint supports to the right of $T>0$ with output bound $C_f e^{\eta T}e^{-|t-T|}$ before unbalancing.
Integrating against $e^{-t/2}$ gives $O_f(e^{-(1/2-\eta)T})$.
Reverse the orientation for the other end.
We take $k\ge2$ large enough for all these bounds.
The norms of discarded balanced tails of a fixed seam tend to zero in $\norm{\cdot}_{\eta,k}$ under smooth cutoffs equal to one on $[-N,N]$ and zero outside $[-N-1,N+1]$, with uniformly bounded derivatives of each fixed order.

\subsection{The frame and its length}\label{sec:frame}

A pole is a finite real linear combination of place and time cells on one axis (\Sone, Definition~2.2).
At the chosen level, a place $v$ above a rational place $v_0$ has mass $\beta_v=[F_v:\mathbb Q_{v_0}]/[F:\mathbb Q]$, and a time interval of one label has mass its length divided by $|G|$.
The pole mass is the integral of the pole with these cell measures.
A uniform pin of duration $s$ above one rational place has mass $s$.
A pin divisor of durations $d_v$ has mass $\sum_v\beta_v d_v$.
We may adjust a pole by any signed mass over a fresh rational prime.
A rectangle has zero thickness on every pair.

A frame $\RR$ is a functor from the pointwise ordered divisors to cochain complexes in an abelian category, with the rules of \Sone, Definition~11.7.
For $U\subseteq V$ choose allowances on the pairs internal to $U$ and let $a_i$ be their sum at $i$.
The \emph{inertia} bounds of \Sone, Definition~11.5, are
\begin{align}
 w_i\le-a_i\ (i\in U)&\ \Longrightarrow\ H^j\RR(D)=0\quad (j<|U|),\label{eq:lower}\\
 w_i\ge a_i\ (i\in U)&\ \Longrightarrow\ H^j\RR(D)=0\quad (j>n-|U|).\label{eq:upper}
\end{align}
The tests hold for every such choice and use the full adjusted widths on the left.
A twist is \emph{wide} if the second test holds on $V$ for some allowances.
The empty set bounds the degrees by $[0,n]$.
Thus at a wide twist only the sections $\Gamma(D)=H^0\RR(D)$ remain.

A cut is an effective increment.
For cuts $\mathcal L=(P_1,\ldots,P_s)$, the \emph{slot} $K_{\mathcal L}\RR(D')$ is the iterated cone with top $D'$.
It has $\RR(D'-\sum_{j\in J}P_j)$ in outer degree $-|J|$, with the usual alternating maps.
At any finite list of twists and slots, \Sone, Lemma~11.9, computes cohomology by finite complexes of wide sections.
Thus all the length calculations below take place in the given full abelian subcategory.
With $\Delta_P f(D)=f(D+P)-f(D)$, additivity gives
\begin{equation}\label{eq:slot}
 \chi\big(K_{\mathcal L}\RR(D')\big)
       =\Big(\prod_{j=1}^s\Delta_{P_j}\Big)\chi\Big(D'-\sum_{j=1}^sP_j\Big).
\end{equation}
The Euler characteristic on the left includes negative degrees.
If every corner is wide, truncating gives a complex of sections in degrees $[-s,0]$ and
\begin{equation}\label{eq:quot}
 H^0K_{\mathcal L}\RR(D')=\Gamma(D')\Big/\sum_{x\in\mathcal L}I_x,
 \qquad I_x=\im\big(\Gamma(D'-x)\longrightarrow\Gamma(D')\big).
\end{equation}

Here are the rules for cuts that we use.
Disjoint unary cuts on the same axis have acyclic double slot, also after any further cuts, by the Chinese remainder rule and finite totalization.
The slot of uniform pins at distinct rational places on different axes is unchanged up to quasi-isomorphism by any effective seam increase between the pinned axes, even with additional cuts (\Sone, Corollary~11.20).
For the next statement, the graph consists of \emph{cuts} and is independent of the graph of the base divisor.

\begin{proposition}[Forest bound, S1, Theorem~11.23 and p.~78]\label{prop:cuts}
If the compact effective seam cuts form a forest with at most one unary cut per component, including isolated vertices, a list of $s$ such seam and unary cuts has slot cohomology in $[0,n-s]$ at every twist.
The same bounds hold with one-sided seams oriented toward roots, marks only at roots, when relative time is bounded above from child to parent.
\end{proposition}
For the last assertion \Sone, Lemma~11.19, supplies the uniform pin guards required by the variant on p.~78.
The remaining frame rules used here concern guards, which we describe at the point of comparison in \Cref{sec:comparison}.

%% file: sections/03-reduction.tex
\section{Deletion with inactive axes}\label{sec:reduction}

Deleting a vertex by a unary difference leaves a cut on that vertex.
Separating components by induction requires a different operation, keeping one component at large widths while varying another.
We work inside the original frame throughout, retaining the inactive axes and their incident masses.

\subsection{The induction statement}

Partition $V=A\sqcup S\sqcup Z$.
The $d=|A|$ axes in $A$ are active.
On each axis of $S$ fix one effective unary cut, giving a list $\mathcal P_S$ of size $s$.
Fix all unary poles outside $A$ and all seams with at least one endpoint outside $A$.
Impose the following two conditions.
\begin{enumerate}
\item Every seam between $Z$ and $A$ is null.
\item The axes of $Z$ are strictly wide internally. For some allowances on pairs within $Z$, the sum at each of its vertices is strictly less than its full adjusted width.
\end{enumerate}
The seams touching $S$ are unrestricted.
Let
\[
 Y(D)=K_{\mathcal P_S}\RR(D),\qquad
 \chi_Y(D)=\sum_j(-1)^j\ell H^jY(D).
\]
An active rectangle has all seams within $A$ identically zero.
Let $\lambda_Y$ be $\chi_Y$ on one such rectangle with every active width one.
For $d=0$ set $\lambda_Y=\chi_Y(D)$.

\begin{proposition}[Active axes]\label{prop:active}
For every such partition and fixed data, $\lambda_Y$ is independent of the reference rectangle, $\lambda_Y\ge0$, and
\begin{equation}\label{eq:active}
                    \chi_Y(D)=\lambda_Y\F_A(w(D)).
\end{equation}
Only the seams within $A$ enter the pair and cycle weights on the right.
\end{proposition}

We induct on $d$, simultaneously for all admissible inactive data.
The case $A=V$ implies \Cref{thm:main}.
After establishing the deletion identity for a given $d$, we will induct on the number of allowed nonnull pairs within $A$.
This second induction concerns graphs on the same active set.

\subsection{Inertia and the boundary}\label{sec:inertia}

\begin{lemma}\label{lem:inertia}
For $T\subseteq A$ choose allowances only within $T$, with sums $a_i$.
If $w_i\le-a_i$ on $T$, then $\ell H^jY(D)=0$ for $j<|T|$.
If $w_i\ge a_i$ on $T$, then $\ell H^jY(D)=0$ for $j>d-|T|$.
For strict tests these are vanishing statements for the objects.
\end{lemma}

\begin{proof}
Changing a unary pole on an axis of $S$ by a signed pin disjoint from its cut preserves the slot up to quasi-isomorphism.
For an increase the comparison cone contains the disjoint pair, and for a decrease use the reverse comparison.
This argument allows further cuts.
For a strict lower test on $T$, count $S\cup T$ in \eqref{eq:lower}.
Make the entries of the $S$--$T$ allowances on $T$ small enough to fit the strict margins.
Choose any allowances inside $S$ and lower all widths on $S$ by disjoint pins until every corner meets the test.
The lower bound $s+|T|$ at each corner loses at most $s$ under the outer grading.
For a strict upper test, count $S\cup Z\cup T$ in \eqref{eq:upper}.
The $Z$--$T$ allowances are zero, and the margins on $Z$ and $T$ absorb the small entries from pairs to $S$.
Raise the widths on $S$ as needed.
The resulting upper bound is $n-s-|Z|-|T|=d-|T|$, with no loss under totalization.

For equality in either test we recall the argument on p.~109 of \Sone.
In any fixed finite slot $K_{\mathcal L}$ take a depth-one unary cut $Q$ on a time cell of the axis to be moved.
Partition the cell into $N$ disjoint intervals of positive length, with corresponding cuts $Q_h$.
The Chinese remainder decomposition gives
\[
 K_{\mathcal L,Q}\RR(D)\simeq
             \bigoplus_{h=1}^N K_{\mathcal L,Q_h}\RR(D).
\]
Indeed, on the charts the quotient for the sum of disjoint cuts is the direct sum of their quotients by the calculation following \Sone, Lemma~11.16.
The slot comparison of Proposition~11.14 there allows all the remaining cuts.
One summand has total cohomology length at most $1/N$ of the fixed total on the left.
It is the cone of the increase from $D-Q_h$ to $D$ after the other cuts.
The long exact sequence bounds the absolute change of each cohomology length by this total.
For an upward change decompose at $D+Q$ and use that the $Q_h$-slot at $D+Q_h$ maps by a quasi-isomorphism to the one at $D+Q$, by disjointness from $Q-Q_h$.
These totals are finite by \Sone, Lemma~11.9.
For finitely many comparisons one may sum the totals before choosing $h$.
Move the required axes successively in the appropriate direction, choosing $N$ anew to keep the total error arbitrarily small.
Strict tests now apply with the original allowances.
Letting the error tend to zero proves the length assertions.
\end{proof}

\begin{lemma}\label{lem:mono}
An effective seam increase on an active pair induces a monomorphism on $H^0Y$ at any twist.
If the active widths are sufficiently large for a prescribed finite set of active twists, the poles on $S$ can be raised disjointly from their cuts to make every original corner, including those for $\mathcal P_S$, wide.
\end{lemma}
\begin{proof}
Split a nonnegative seam by a smooth nonnegative partition of unity subordinate to $t\le1$ and $t\ge0$, and apply the two increases successively.
Reverse the second orientation so relative time is bounded above.
Each single new cut together with $\mathcal P_S$ meets \Cref{prop:cuts}.
The comparison cone has no negative cohomology, giving injectivity.
There is no width condition on the intermediate twist.
For the second assertion give all active axes strict margins for their internal allowances in the finite set.
Apply the strict upper argument of \Cref{lem:inertia} with $T=A$ simultaneously at all these twists, taking maxima of the needed increases on $S$.
No pole in $Z$ moves.
\end{proof}

\subsection{The coefficient of a unary difference}

On active rectangles the inertia tests at nonzero widths leave positive length only in the degree equal to the number of negative active widths.
Moreover, two disjoint unary differences on the same active axis annihilate $\chi_Y$ by \eqref{eq:slot} and the Chinese remainder rule.
The sign-linearity lemma of \Sone, Lemma~13.3, therefore gives
\begin{equation}\label{eq:rect}
                   \chi_Y=\lambda_Y\prod_{i\in A}w_i,\qquad \lambda_Y\ge0 .
\end{equation}
Its offsets are exactly the fixed incident masses, and arbitrary signed pins at fresh primes are available.
This proves independence of the reference choice.
When $d=0$, \Cref{lem:inertia} with $T=\emptyset$ gives the sign.
Thus \Cref{prop:active} holds for $d=0,1$.

Assume $d\ge2$ and \Cref{prop:active} for fewer active axes.
Let
\[
          \E_A(D)=\chi_Y(D)-\lambda_Y\F_A(w(D)).
\]
We often suppress the dependence on the fixed data and on the seams in this notation.

\begin{lemma}[Unary deletion]\label{lem:delete}
For a signed unary change $P$ at $i\in A$,
\begin{equation}\label{eq:delete}
       \Delta_P\chi_Y(D)
       =\lambda_Y\mass(P)\F_{A\setminus\{i\}}(w(D)).
\end{equation}
In particular $\E_A$ is independent of all active unary data.
\end{lemma}
\begin{proof}
First take an effective unary cut $P_i$ on every active axis.
We claim
\begin{equation}\label{eq:fulldiff}
        \prod_{i\in A}\Delta_{P_i}\chi_Y
                   =\lambda_Y\prod_{i\in A}\mass(P_i).
\end{equation}
Fix $i$ and move all other active axes into $S$, with their new cuts and their increased poles at the top.
The one-axis case of \eqref{eq:active} shows that the left side depends on $P_i$ linearly through its mass alone.
Repeat this replacement one coordinate at a time.
It suffices to use unit uniform pins above distinct rational primes.
By \Sone, Corollary~11.20, this full slot is invariant under changes of all active seams, including in the presence of $\mathcal P_S$.
For signed changes compare both seams to a common smooth effective majorant.
Such a majorant exists by bounding their balanced functions by a multiple of $e^{-a'\sqrt{1+t^2}}$ with $1/2<a'$ less than their decay rates, then unbalancing.
Clear the active seams and apply \eqref{eq:rect} to obtain \eqref{eq:fulldiff}.

Now take just one effective cut $P$ on $i$ and move $i$ into $S$, with top $D+P$.
The new active diagram $Y'$ has normalization $\lambda_{Y'}$.
To determine it, set just the seams among $A\setminus\{i\}$ to zero and take a unit unary difference at every remaining active vertex.
By \eqref{eq:rect} for $Y'$ this gives $\lambda_{Y'}$.
By \eqref{eq:fulldiff} for $Y$ it gives $\lambda_Y\mass(P)$.
The induction hypothesis now gives \eqref{eq:delete} with the surviving seams restored.
Their endpoint widths still include all masses from $i$.
Signed changes are differences of effective changes at translated bases.
Finally, the covers using $i$ as a singleton give exactly this difference for $\lambda_Y\F_A$.
\end{proof}

\subsection{Reduction to the connected step}\label{sec:connected}

For fixed $d\ge2$ let $J$ be a set of allowed pairs of active vertices.
We require the packets outside $J$ to vanish, allowing arbitrary thickness there with this property.
Within $J$ all signed bases are allowed, including seams whose packets vanish.
This convention matters when taking mixed differences.

If all active packets vanish, put all active widths at zero by \Cref{lem:delete}.
Counting $A$ in both tests in \Cref{lem:inertia} forces every length to vanish.
The cover sum is also zero, so $\E_A=0$ at all widths.

Suppose $A=A_1\sqcup A_2$ with both parts nonempty and all cross packets zero.
By unary independence we may give both parts strictly wide internal widths.
Move $A_2$ into $Z$.
Induction on $d$ gives $\chi_Y$ as $\F_{A_1}$ times the Euler characteristic with seams inside $A_1$ zero and widths there one.
In that last expression return $A_2$ to activity and freeze $A_1$ instead.
The new frozen set is admissible because $A_1$ has unit widths, zero internal seams and null seams to the old $Z$.
A second application of induction gives a factor $\F_{A_2}$.
The remaining value is $\lambda_Y$ by the all-null case, since the cross seams may still have mass.
This proves \eqref{eq:active} by multiplicativity of the cover sum across components.

We isolate the two remaining steps to make clear where the induction hypotheses enter.
\begin{proposition}[Tree case]\label{prop:tree}
Under the induction hypothesis on $d$, \eqref{eq:active} holds when the active nonnull graph is a tree.
\end{proposition}
\begin{proposition}[Cycle step]\label{prop:cycle}
Assume the induction hypothesis on $d$ and let $J$ be connected and contain a cycle.
If \eqref{eq:active} holds whenever the active nonnull pairs lie in a proper subset of $J$, then it holds for all bases supported spectrally on $J$.
\end{proposition}

\begin{proof}[Proof of \Cref{prop:active} from \Cref{prop:tree,prop:cycle}]
With $d$ fixed, induct on $|J|$.
The zero and disconnected cases were proved above without the induction on $|J|$.
If a permitted packet vanishes, discard that pair from $J$.
Otherwise a connected graph is either a tree or meets the hypotheses of \Cref{prop:cycle}.
This closes both inductions.
\end{proof}

\graphformula*
\begin{proof}[Proof of \Cref{thm:main}]
Take $A=V$ and $S=Z=\emptyset$ in \Cref{prop:active}.
The active rectangle of unit widths is wide and has only degree zero, so its Euler characteristic equals the section length $\lambda$.
The arithmetic normalization was identified after the statement in \Cref{sec:intro}.
\end{proof}

We prove the cycle step next and give the tree proof in \Cref{app:forest}.
For two vertices that proof uses the comparison below with two increments on the same pair.
The comparison uses only \Cref{lem:delete} and the frame rules, so this order introduces no dependence on the tree case in dimension $d$.

%% file: sections/04-comparison.tex
\section{A path and a closing edge}\label{sec:comparison}

Fix the active data of \Cref{sec:reduction} with $d\ge2$ and assume \Cref{lem:delete}.
Choose a spanning tree $T$ on $A$ and a path
\[
                       v_0\longrightarrow v_1\longrightarrow\cdots
                         \longrightarrow v_h
\]
in $T$ with $h\ge2$.
Orient the other edges of $T$ toward the path.
Choose compact smooth effective increments $a_i$ on $v_{i-1}v_i$, $b_f$ on each off-path edge $f$, and $c$ on $v_0v_h$, read from $v_0$ to $v_h$.
Set
\[
       a=a_1*\cdots*a_h,\qquad M=\prod_f\mu(b_f),\qquad
       \Delta_T=\prod_{i=1}^h\Delta_{a_i}\prod_f\Delta_{b_f}.
\]
We also allow $d=2$, $h=1$, when $a_1$ and $c$ are separate increments on the same pair and $M=1$.
\Cref{fig:path} illustrates the orientations. All seam increments leave the \emph{unary poles} fixed, so the adjusted widths change.

\begin{proposition}[Path comparison]\label{prop:path}
If
\begin{equation}\label{eq:gap}
 \dist\big(\supp_t a_1+\cdots+\supp_t a_h,\ \supp_t c\big)>0 ,
\end{equation}
then at every signed base, with no restrictions on the other seams,
\begin{align}
 \Delta_T\Delta_c\chi_Y
 &\le\lambda_Y M\{\mu(a)\nu(c)+\nu(a)\mu(c)-B(a,c)\}\notag\\
 &=\lambda_Y\Delta_T\Delta_c\F_A .\label{eq:path}
\end{align}
Here $\supp_t$ denotes the projection of the support onto the time axis.
\end{proposition}

\begin{figure}[!hb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,thick,
 dot/.style={circle,draw=ink,fill=white,minimum size=6.5mm,inner sep=1pt,font=\small},
 link/.style={->,draw=ink}, arcname/.style={font=\small,fill=white,inner sep=1pt}]
 \foreach \i in {0,...,3}{\node[dot] (v\i) at (2.35*\i,0) {$v_{\i}$};}
 \foreach \i/\j in {0/1,1/2,2/3}
     \draw[link] (v\i) -- node[arcname,above=2pt] {$a_{\j}$} (v\j);
 \node[dot] (x) at (-1.55,1.15) {$x$};
 \node[dot] (y) at (8.6,1.15) {$y$};
 \draw[link] (x) -- node[arcname,above right=1pt] {$b_1$} (v0);
 \draw[link] (y) -- node[arcname,above left=1pt] {$b_2$} (v3);
 \draw[->,dashed,draw=pine] (v0) to[out=45,in=135] node[arcname,text=pine] {$h_2$} (v2);
 \draw[->,dashed,draw=pine] (v0) to[out=72,in=108] node[arcname,text=pine] {$h_3$} (v3);
 \draw[->,draw=claret] (v0) to[out=-32,in=-148] node[arcname,text=claret] {$c$} (v3);
 \draw[draw=claret] (v3) -- (8.1,0) -- (8.1,-.17) -- (8.1,.17);
 \node[anchor=west,font=\small,text=claret] at (8.16,0) {$P$};
\end{tikzpicture}
\caption{The solid tree has root $v_3$. For one choice of small path pieces, the dashed guards first replace $a_1,a_2$ by $h_2$ and then $h_2,a_3$ by $h_3$. Comparing $h_3$ with the closing increment $c$ produces a pin $P$ at the root. The off-path cuts stay in both quotients and contribute $\mu(b_1)\mu(b_2)$.}
\label{fig:path}
\end{figure}

\subsection{The two mixed differences of the cover sum}\label{sec:count}

For $h\ge2$, expand the $d$ differences in the $d$ distinct chosen edges.
A singleton width is affine in the increments and can supply only one variable in a monomial.
A pair uses at most one distinct edge variable, even though its energy is quadratic.
A cycle on $j$ vertices uses at most $j$ variables, with equality only if its edges are all selected.
Every monomial surviving all differences must therefore come from singletons alone or from the unique cycle of $T\cup\{v_0v_h\}$ and singletons elsewhere.
In particular no other seam in the base can enter the answer.

With only singletons, every leaf off the path must supply its incident edge.
Continuing inward gives $M$.
The cycle admits two assignments of edges to endpoints, contributing $\mu(a)\nu(c)$ and $\nu(a)\mu(c)$ by \eqref{eq:conv}.
If the cycle is used as a block, its separate real linearity gives $-B(a,c)$, and the other vertices again give $M$.
This proves the equality in \eqref{eq:path}.
For $d=2$, expand $w_{v_0}w_{v_1}-E(p)$ in two increments on its only pair to obtain the same identity.

We also need the analogous computation with a unary cut $P$ at $v_h$ replacing $c$.
By \Cref{lem:delete},
\begin{equation}\label{eq:pin}
 \Delta_T\Delta_P\chi_Y
   =\lambda_Y\mass(P)\,\Delta_T\F_{A\setminus\{v_h\}}
   =\lambda_Y\mass(P)\,M\prod_{i=1}^h\mu(a_i).
\end{equation}
The $d-1$ tree variables must be supplied by $d-1$ vertices.
A pair would lose a variable and the tree contains no cycle.
Starting from the leaves, each nonroot supplies the mass of the edge pointing to its parent, including edges to the deleted root.
By the equality in \eqref{eq:path} and unary independence of $\E_A$, the left side of \eqref{eq:path} is independent of active unary data.
We can thus raise active widths separately for each comparison below.

\subsection{Quotients at one top twist}\label{sec:guards}

First suppose each $a_i$ is supported on one group label in a time interval of diameter at most $\delta$, and has height at most $\delta$.
The path length and all ambient compact support ranges are fixed.
Set $h_1=a_1$.
For $2\le j\le h$ take a compact effective cut $h_j$ from $v_0$ to $v_j$ with
\begin{equation}\label{eq:guard}
      h_j(xy)\ \ge\ h_{j-1}(x)+e^{-t_x}a_j(y)
          \qquad\text{whenever }h_{j-1}(x)a_j(y)>0 .
\end{equation}
Choose the ordered product label and use a smooth plateau over the sum of the previous two time intervals, enlarged by $\delta$ on either side.
The factors $e^{-t_x}$ are bounded on the fixed ranges.
Induction gives height and diameter $O(\delta)$ for all $h_j$, with constants independent of the pieces.
The final plateau contains the time sums under consideration in its support, and $h_h$ is separated from $c$ for sufficiently small $\delta$.
Zero increments can be omitted since the mixed difference then vanishes.

To check the units, take $x=x_{v_0}x_{v_{j-1}}^{-1}$ and $y=x_{v_{j-1}}x_{v_j}^{-1}$.
The product is $x_{v_0}x_{v_j}^{-1}$.
Dividing the two absolute thicknesses by $e^{t_{v_0}}$ gives exactly the right side of \eqref{eq:guard}.
Thus Rule~4 of \Sone, Definition~11.7, makes $h_j$ a guard for $h_{j-1},a_j$.
Rule~3 makes any pin divisor $P$ at $v_h$ meeting the local costs of $h_h,c$ a guard for this last pair.
For $h=1$ we use just Rule~3.

Take a common top twist $D'$ obtained by adding all the tree increments and $c$ to the given base, with unary poles adjusted high enough for every required comparison.
Specifically, include all corners for the two lists $(\mathcal P_S,T,c)$ and $(\mathcal P_S,T,P)$ and all corners of both double slots in each guard map, at tops $D'-G$ and $D'$ for the relevant guard $G$.
There are finitely many corners.
Raise active poles first, then apply \Cref{lem:mono} on $S$.
The latter shifts preserve slots containing $\mathcal P_S$.
At this common top, if $G$ guards $u,v$, the map
\[
        H^0K_{u,v}\RR(D'-G)\longrightarrow H^0K_{u,v}\RR(D')
\]
is zero by \Sone, Definition~11.6.
Using \eqref{eq:quot} at both tops gives $I_G\subseteq I_u+I_v$.
Consequently
\begin{equation}\label{eq:contain}
 I_P\subseteq I_{h_h}+I_c\subseteq I_{a_1}+\cdots+I_{a_h}+I_c .
\end{equation}
Adding the same images of the off-path and inactive cuts preserves inclusion.
Hence $H^0K_{T,P}Y(D')$ surjects onto $H^0K_{T,c}Y(D')$.
We have used the guard maps only on double slots of the original frame.

By \Cref{prop:cuts}, $K_TY$ at both $D'$ and $D'-c$ has no negative cohomology.
The wide corners give no positive cohomology.
Adding $c$ by a cone leaves only degrees $-1,0$, whereas adding $P$ gives a marked tree and leaves only degree zero.
Thus \eqref{eq:slot}, \eqref{eq:contain} and \eqref{eq:pin} give
\begin{align}
 \Delta_T\Delta_c\chi_Y
 &\le\ell H^0K_{T,c}Y(D')\le\ell H^0K_{T,P}Y(D')\notag\\
 &=\lambda_Y M\mass(P)\prod_{i=1}^h\mu(a_i).\label{eq:piece}
\end{align}
The two differences are evaluated back from the same top, with different starting twists.
The computation in \Cref{sec:count} made the pin expression independent of the starting twist and the other expression independent of the unary poles.
This is why \eqref{eq:piece} applies at the desired base.

\subsection{The local cost and convolution}\label{sec:cost}

We now bound the mass of the pin in \eqref{eq:piece}.
Write $K$ for the compact sum of the original path time supports, and take a fixed compact neighborhood $K'$ of $K$ still separated from $\supp_t c$.
Use a common totally imaginary level.
The kernels of \Sone, \S13.4, with second input $c$, are as follows.
At an infinite place $v$ let $\kappa_+=1$ and let $\kappa_-$ be complex conjugation at $v$.
At a finite place $v$ above $q$ put $l=\log q$, let $I_v$ be inertia and $\phi_v$ a lift of arithmetic Frobenius.
On $K'\times G$ the kernels are
\begin{align}
 V_v^c(t,g)
 &=\frac12\sum_{\sigma=\pm1}\int_\R
           \frac{c(y,g\kappa_\sigma)}{|e^{-t}-\sigma e^{-y}|}\,dy
          &&(v\mid\infty),\label{eq:inf}\\
 V_v^c(t,g)
 &=l\sum_{m\in\Z\setminus\{0\}}e^{\min(t,t+ml)}
          \frac1{|I_v|}\sum_{\tau\in I_v\phi_v^m}c(t+ml,g\tau)
          &&(v\mid q).\label{eq:finite}
\end{align}
Only finitely many $(q,m)$ can occur by the bounded time ranges.
The kernels are continuous there, and the polarized explicit formula (\Sone, Lemma~13.7) gives for every smooth effective $r$ supported in $K'\times G$
\begin{equation}\label{eq:explicit}
     \int_X r(x)\sum_v\beta_v V_v^c(x)\,dx
           =\mu(r)\nu(c)+\nu(r)\mu(c)-B(r,c).
\end{equation}

\begin{lemma}[Uniform cost for a path piece]\label{lem:cost}
For the small pieces of \Cref{sec:guards}, the pin durations $d_v$ can be chosen zero outside a fixed finite set of places and, simultaneously for all $x_i\in\supp a_i$, to satisfy
\[
                 d_v\le V_v^c(x_1\cdots x_h)+o(1).
\]
The error is uniform over all choices of pieces as $\delta\downarrow0$, at fixed level, path, ambient supports, gap and closing increment.
\end{lemma}
\begin{proof}
We detail the local estimate of \Sone, Lemma~13.8, pp.~101--102, because only the final guard, rather than the path increments, is an input to the local tests.
Take $d_v$ to be the supremum in \Sone, Definition~6.3, with empty supremum zero.
Put $H=h_h$ and take a tested pair with first point $(t,g)$ active for $H$.
The single label of $H$ fixes the chart at the other endpoint to be $gv$.

At infinity orient the coordinate of the first point as $e^{-t}$.
The two possible labels in this chart are $g\kappa_\sigma$ with coordinates $\sigma e^{-y}$.
With no pin on the first axis the test is the infimum, for $z$ strictly between the two points, of
\[
            \frac12\sum_{\sigma=\pm1}
             \int_\R\frac{(H+c)(y,g\kappa_\sigma)}
                         {|\sigma e^{-y}-z|}\,dy .
\]
The distance from $e^{-t}$ to every coordinate of $c$ in the chart is bounded below uniformly, by compactness and the time gap.
Move $\sqrt\delta$ toward the second point to choose $z$.
The $H$-coordinates lie within $O(\delta)$ of $e^{-t}$, so their denominators are at least $\sqrt\delta/2$ for small $\delta$.
Their integrated numerator is $O(\delta^2)$.
The $c$ part changes from \eqref{eq:inf} by $O(\sqrt\delta)$, and the $H$ part is $O(\delta^{3/2})$.

At a finite place the test takes pairs in the same orbit.
From $x=(t,g)$ this orbit consists of $(t+ml,g\tau)$ with $\tau\in I_v\phi_v^m$.
For $\delta$ small the diameter of $H$ is less than $\log 2$, so $x$ is its only active point in the orbit.
Every active point of $c$ there has $m\ne0$.
Its similarity to $x$ in Definition~6.3(ii) is
$l e^{\min(t,t+ml)}/|I_v|$, since the equal-time ramification term is absent.
If $y$ is the other tested point, the test sums thicknesses times the similarities to $x$ capped at the similarity of $x,y$.
The uncapped contributions of $c$ give \eqref{eq:finite}.
The cap bounds the contribution of $x$ by $O(\delta)$, uniformly because there are only finitely many possible $(q,m)$.
Without such an orbit there is no test.

In both cases the first point has the product label and time within $O(\delta)$ of every time sum of the selected pieces.
Uniform continuity of the finitely many kernels on $K'\times G$ allows evaluation at any of these sums before taking the supremum.
\end{proof}

\begin{proof}[Proof of \Cref{prop:path}]
For each original path increment use a smooth nonnegative partition of unity in time, split by label and divide each part into sufficiently many equal shares.
This gives $a_i=\sum_j a_{i,j}$ with the required diameter and height bounds.
Fix an ordering for each sum.
For a tuple $(j_1,\ldots,j_h)$ use \eqref{eq:piece} at the original base increased on path edge $i$ by $\sum_{k<j_i}a_{i,k}$.
These bases make the left sides telescope, one coordinate at a time.
The off-path increments and $c$ have not been subdivided.

On the right use $\mass(P)=\sum_v\beta_v d_v$ and \Cref{lem:cost}.
Integrate the resulting bound against $\prod_i a_{i,j_i}(x_i)\,dx_i$, whose integral is precisely the path mass product in \eqref{eq:piece}.
After summation the total error is at most $\lambda_Y M\,o(1)\prod_i\mu(a_i)$.
Let $\delta$ tend to zero to obtain
\[
 \Delta_T\Delta_c\chi_Y
 \le\lambda_Y M\int_{X^h}
   \left(\prod_{i=1}^h a_i(x_i)\right)
   \sum_v\beta_v V_v^c(x_1\cdots x_h)\,dx_1\cdots dx_h .
\]
The pushforward by ordered multiplication has density $a_1*\cdots*a_h$.
Apply \eqref{eq:explicit} to this effective compact seam, which satisfies the gap condition, and use \Cref{sec:count}.
\end{proof}

%% file: sections/05-interpolation.tex
\section{From one inequality to an identity}\label{sec:interpolation}

Fix a connected allowed edge set $J$ containing a cycle.
Assume the result for every proper subset as in \Cref{prop:cycle}.
Choose a spanning tree $T\subset J$ and one edge $e\in J\setminus T$.
Its endpoint path in $T$ has $h\ge2$.
With the orientations of \Cref{sec:comparison}, we have proved
\begin{equation}\label{eq:oneside}
                  \Delta_T\Delta_c\E_A\le0
\end{equation}
for the indicated effective compact increments satisfying \eqref{eq:gap}.
Crucially, the base may vary freely on $J$.
We first identify a class of limits at which the error is controlled.

\Needspace{5\baselineskip}
\begin{lemma}[Approach to a missing edge]\label{lem:small}
At a fixed level let $D_j$ be a sequence of allowed divisors with the same inactive data.
Suppose the packet on some fixed edge $g\in J$ has representatives $f_j$ with $\norm{f_j}_{\eta,k}\to0$, and the other active packets admit uniformly bounded representatives in this norm.
Then $\E_A(D_j)\to0$.
\end{lemma}
\begin{proof}
By \Cref{lem:represent} take effective seams $s_j^+,s_j^-$ on $g$ with packets $\mathcal P(f_j)$ and $-\mathcal P(f_j)$ and both masses tending to zero.
By \Cref{lem:delete} reset the active widths of $D_j$ to a common large constant, independently of their original unary parts.
The estimate \eqref{eq:allow} permits a constant independent of $j$ for which
\[
                     D_j-s_j^+,\quad D_j,\quad D_j+s_j^-
\]
are all strictly wide on the active axes, after omitting finitely many indices.
In fact $g$ is null at the two outside twists, and its change of each width is $o(1)$.
All three have Euler characteristic equal to the length of $H^0Y$ by \Cref{lem:inertia}.
Applying \Cref{lem:mono} twice gives
\[
   \lambda_Y\F_A(D_j-s_j^+)\le \chi_Y(D_j)
                \le \lambda_Y\F_A(D_j+s_j^-),
\]
where the two outside expressions use the induction hypothesis on $J\setminus\{g\}$.
Here and below $\F_A(D)$ means evaluation with both widths and seam data of $D$.
By \eqref{eq:l2} and \eqref{eq:abs} each pair or cycle weight involving $g$ tends to zero and all other weights stay bounded.
There are finitely many covers.
Thus the outside values differ from $\lambda_Y\F_A(D_j)$ by $o(1)$.
The argument placed no bound on the original masses.
\end{proof}

\begin{proof}[Proof of \Cref{prop:cycle}]
Fix the compact effective increments on $T$ and all base seams except that on $e$.
Write $r$ for the latter and $f(r)=(\Delta_T\E_A)(r)$.
Choose by \Cref{lem:represent} effective seams $c^+,c^-$ on $e$ supported on a half-line strictly to the right of the sum of the path supports, with packets $\alpha(r)$ and $-\alpha(r)$.
Use smooth compact truncations $c_N^\pm$ as in \Cref{sec:inputs}.
By \eqref{eq:oneside},
\begin{equation}\label{eq:squeeze}
                 f(r+c_N^-)\le f(r)\le f(r-c_N^+).
\end{equation}
For the second inequality the base is $r-c_N^+$ and the increment is $c_N^+$.
Both applications use only positive increments.
At every corner of the tree difference, the closing packet on the left is represented by the negative of the discarded balanced tail of $c^-$, and that on the right by the discarded balanced tail of $c^+$.
Thus \Cref{lem:small} sends both outside terms to zero.
It follows that
\[
                      \Delta_T\E_A=0
\]
for every base allowed on $J$.

Every real compact smooth increment on a tree edge is a difference $u-v$ of two effective compact smooth increments, by adding a sufficiently large smooth plateau.
For translation $\mathsf T_x$ we have
$\Delta_{u-v}=\mathsf T_{-v}(\Delta_u-\Delta_v)$.
Applying this identity on each edge extends the vanishing to signed compact increments.

Finally split each original tree seam $p_f$ into a compact truncation $p_{f,N}$ and a tail $p_f-p_{f,N}$.
Start with all the tails and take the tree difference in the compact truncations.
The unique corner containing no tail is the original value with coefficient one.
Every other corner has a tree packet with representative tending to zero, while the remaining representatives stay bounded.
By \Cref{lem:small} these finitely many terms tend to zero.
The vanishing of the mixed difference proves $\E_A=0$.
\end{proof}

\paragraph{The triangle as a stand-alone case.}
For three axes with no inactive data, one can start directly from the unary differences on p.~111 of \Sone.
They give unary independence of $\chi-\lambda m$, hence also of $\chi-\lambda(m-B(p*q,r))$.
For a pin on vertex $3$, the difference is $\lambda\mass(P)(w_1w_2-E(p))$.
Applying the path increments on $12,23$ leaves $\lambda\mass(P)\mu(a_1)\mu(a_2)$, exactly \eqref{eq:pin}.
The comparison therefore uses only the path of length two, and the outside terms in \Cref{lem:small} are forests covered by \Sone, Theorem~13.17.
The squeeze and the final two tail differences prove \eqref{eq:triangle} with the factor $\lambda$ in a general frame.
Neither the higher-dimensional induction nor the transfer argument of \Cref{app:forest} is needed for this case.

%% file: sections/06-stability.tex
\section{The spectral determinant and stability}\label{sec:stability}

From here on we work with the polynomial $\F$.
By \Cref{thm:main} every width identity for $\F$ transfers to the Euler characteristic with the factor $\lambda$.
Statements about its roots transfer when $\lambda>0$.
We will first work with finite conjugation-closed subsets of the spectral index set, retaining all multiplicities on each subset.

\subsection{Two determinant expressions}

Let $d_u=\dim\rho$ and let $K_u$ be the Hermitian matrix with zero diagonal blocks and
\[
        K_u[j,i]=A_{ij}(u).
\]
A block column is the source and a block row the target.
For a finite spectral subset $\Omega$ write $\F^\Omega$ for the truncated cover polynomial, keeping $w$ fixed.
One description is the $\tau$-determinant of \cite[eq.~(1)]{kl20}, \cite[\S7.3.1]{kl22}.
Use the real algebra and trace
\[
   \R\oplus\prod_{u\in\Omega}M_{d_u}(\C),\qquad
   \tau(s,(X_u))=s+\frac12\sum_{u\in\Omega}m_u\re\tr X_u .
\]
Take diagonal entries $(w_i,0)$ and entries $(0,(-K_u[i,j])_u)$ off the diagonal.
In the signed permutation expansion, take $\tau$ of the ordered product on each permutation cycle and multiply over cycles.
A transposition gives $-E_{ij}$ with the truncated energy.
The row-first order of multiplication reads the cycle in reverse, which preserves the real trace. A longer permutation cycle has sign $(-1)^{k-1}$ against $k$ minus signs, and the two orientations together give \eqref{eq:cycle}.
This proves the identification.

A different expression makes the stability visible.
For scalar variables $z=(z_i)_{i\in V}$ write $D_z=\diag(z_i I_{d_u})$ in the factor indexed by $u$ and set
\[
 G_\Omega(z)=\prod_{u\in\Omega}\det(I+D_z K_u)^{m_u/2},
\]
initially using the formal square root with constant coefficient one.
Write $z^U=\prod_{i\in U}z_i$.

\begin{lemma}\label{lem:extract}
For arbitrary finite $\Omega$ we have
\begin{equation}\label{eq:extract}
 \F^\Omega(w)=(-1)^n[z^V]\,G_\Omega(z)\prod_{i\in V}(1-w_i z_i).
\end{equation}
\end{lemma}
\begin{proof}
In the ring with $z_i^2=0$ the trace expansion of the logarithm is finite,
\[
     \log G_\Omega=\frac12\sum_{u\in\Omega}m_u
       \sum_{j=2}^n\frac{(-1)^{j-1}}j\tr\big((D_zK_u)^j\big).
\]
For instance this follows by logarithmic differentiation after inserting a scalar parameter in front of $D_zK_u$.
Only walks with distinct vertices before returning survive.
A pair contributes twice to the trace, once per start, giving $-E_{ij}z_iz_j$ in the logarithm.
For a longer cycle the $j$ starts cancel the divisor $j$, and the reverse direction gives the conjugate trace.
Exponentiating selects vertex-disjoint blocks, with the factorial canceled by their orders.
The singleton factors and the outer sign in \eqref{eq:extract} assign an extra $(-1)^j$ to each nonsingleton block of size $j$.
Thus every long cycle has precisely the negative trace weight in \eqref{eq:cycle}.
\end{proof}

\subsection{The half powers}\label{sec:half}

\begin{lemma}\label{lem:root}
If $\Omega$ is closed under conjugation, $G_\Omega$ is a real stable polynomial.
\end{lemma}
\begin{proof}
Each determinant has real coefficients by the principal minor expansion.
When $\operatorname{Im} z_i>0$ for every $i$, the imaginary part of $D_z^{-1}+K_u$ is negative definite.
Thus $\det(I+D_z K_u)\ne0$.
We must still account for half-integral exponents.

For $u\ne\bar u=(\bar\rho,-\gamma)$ the real thicknesses give conjugate block matrices in conjugate bases.
The two determinants agree as polynomials, so their combined exponent is $m_u$.
This includes non-self-conjugate types at $\gamma=0$.

At a fixed point $\gamma=0$, self-conjugacy gives an antiunitary operator $J$ commuting with the representation.
Indeed an intertwiner with its conjugate can be normalized to be unitary by Schur's lemma.
The square of $J$ is a scalar unitary operator, and commutation with $J$ makes this scalar real.
If $J^2=1$ the fixed vectors give a real model.
The Fr\"ohlich--Queyrut root number theorem for representations realizable over $\R$ \cite[Th\'eor\`eme, p.~133]{que} gives global sign $+1$.
The functional equation \cite[(2.1)]{artin} is even about the center, so $m_u$ is even.
This use of the root number requires a real model.

Suppose $J^2=-1$.
The orthonormal pairs $v,Jv$, iterated on their invariant orthogonal complements, give an even dimension $d_u$.
Write $Jv=J_1\bar v$ with $J_1$ unitary and skew-symmetric, and take $J_0$ to be its block diagonal repetition over the vertices.
All the blocks commute with the antiunitary structure since the test functions are real at zero frequency.
As $K_u$ is Hermitian, $K_u J_0=J_0K_u^{\mathsf T}$.
Thus $(D_z^{-1}+K_u)J_0$ is skew-symmetric, and
\begin{equation}\label{eq:pf}
  \det(I+D_zK_u)=
   \left(
     \prod_i z_i^{d_u/2}\,
     \frac{\Pf((D_z^{-1}+K_u)J_0)}{\Pf(J_0)}
   \right)^2 .
\end{equation}
At most $d_u/2$ inverse factors from vertex $i$ occur in a Pfaffian monomial.
The quantity in parentheses is a polynomial with constant term one.
Uniqueness of the normalized formal square root makes it real, and nonvanishing of its square makes it stable.
This is the Pfaffian construction of the quaternionic determinant, compare \cite[Appendix~A, Definition~A.2]{moore}.
No parity of $m_u$ was needed here.
Multiplying the grouped factors proves the lemma.
\end{proof}

\begin{theorem}[Stability]\label{thm:stable}
The multiaffine polynomial $\F(w)$ is real stable.
For $w\in\R^V$ and $a_i>0$ the polynomial $\F(w+ta)$ has $n$ real roots, counted with multiplicity.
For $i\ne j$ and every real $w$,
\begin{equation}\label{eq:rayleigh}
       \F_{V\setminus\{i\}}\F_{V\setminus\{j\}}
                    \ge \F_V\F_{V\setminus\{i,j\}} .
\end{equation}
\end{theorem}
\begin{proof}
Each factor $1-w_i z_i$ is stable in its two variables since the reciprocal of an upper half-plane number has negative imaginary part.
Take the product with $G_\Omega$, differentiate once in each $z_i$, and specialize all $z_i$ to zero.
Differentiation and real specialization preserve stability or give zero \cite[Lemma~2.4]{wag}.
The coefficient of $\prod_iw_i$ in \eqref{eq:extract} is one, excluding zero.
Along an exhaustion by finite conjugation-closed subsets, \eqref{eq:abs} gives coefficientwise convergence.
The degrees are bounded, hence convergence is locally uniform and Hurwitz's theorem \cite[\S2]{wag} gives stability of the nonzero limit.

On a positive line no root lies in the upper half-plane, and the coefficients are real with leading coefficient $\prod_i a_i>0$.
For \eqref{eq:rayleigh} use $\partial_{w_i}\F=\F_{V\setminus\{i\}}$ and the multiaffine Rayleigh inequality \cite[Theorem~5.6]{bra}.
Directly, real specialization leaves $a+bz+cu+dzu$ stable or zero.
If $c,d$ are not both zero, the imaginary part of the root $u=-(a+bz)/(c+dz)$ for $\operatorname{Im}z>0$ is $(ad-bc)\operatorname{Im}z/|c+dz|^2$.
Thus $bc-ad\ge0$, also true if $c=d=0$.
This is exactly the difference of the two sides.
\end{proof}

At a wide twist let $L,L_i,L_j,L_{ij}$ be the lengths of sections there, after unit pole increases at $i$ or $j$, and after both.
The four twists are wide.
Multiaffinity and \eqref{eq:rayleigh} give $L_iL_j\ge LL_{ij}$.

\paragraph{Ordinary complex blocks.}
Suppose the grouped factors consist of ordinary determinants with integer powers.
Take the direct sum of the corresponding Hermitian matrices with repetitions, ordered by vertex, giving $b$ coordinates per vertex and matrix $K$.
Assume $b>0$.
If $S$ chooses one coordinate per vertex, then
\[
                \F^\Omega(w)=b^{-n}\sum_S\det(\diag(w)-bK[S]).
\]
Indeed, for a principal minor on $U$ the omitted choices give $b^{n-|U|}$ extensions, which cancel the scaling after division by $b^n$.
The remaining minor sum is \eqref{eq:extract}.
After reordering coordinates this is the normalized block determinant of \cite[Definition~3.1 and (3.16)]{xu}.
The central quaternionic square root in \eqref{eq:pf} will also allow a coordinate selection, now in pairs.

%% file: sections/07-rank.tex
\section{Bipartite graphs and cohomology at zero width}\label{sec:rank}

Suppose the nonnull graph is bipartite, with a specified bipartition $L\sqcup R$.
For $I\subseteq L$, $J\subseteq R$ write
\[
 T_u[J,I]=(A_{ij}(u))_{j\in J,\,i\in I},\qquad
 r(I,J)=\frac12\sum_u m_u\rank_{\C} T_u[J,I].
\]
Rank is taken on the whole rectangular block matrix at each $u$ before summing.
Define
\begin{equation}\label{eq:astar}
 a_*=\min_{I\subseteq L,\,J\subseteq R}
          \big\{|L\setminus I|+|R\setminus J|+r(I,J)\big\}.
\end{equation}
The values of $r$ are nonnegative integers or $+\infty$, as the proof below shows.
The minimum is finite since taking either set empty gives a bound by the size of the corresponding part.

\begin{theorem}[Rank and middle cohomology]\label{thm:rank}
The polynomial on the diagonal has the expansion
\begin{equation}\label{eq:minor}
     \F(t,\ldots,t)=\sum_{a=0}^{\min(|L|,|R|)}(-1)^a W_a t^{n-2a},
      \qquad W_a\ge0,\quad W_0=1,\quad \max\{a: W_a>0\}=a_* .
\end{equation}
In particular its order at zero is $n-2a_*$.
At zero adjusted widths the complex is acyclic if the bipartition is unbalanced.
When $|L|=|R|=k$ only degree $k$ can occur, and
\begin{equation}\label{eq:length}
       \ell H^k\RR(D)=\lambda W_k .
\end{equation}
For $\lambda>0$ this length is positive if and only if $r(I,J)\ge |I|+|J|-k$ for every $I,J$.
With faithful length and $\lambda>0$, the complex is acyclic exactly when at least one of these inequalities fails.
\end{theorem}

Indeed, once \eqref{eq:minor} is established, applying both inertia tests to the larger part confines the degrees to $[\max(|L|,|R|),\min(|L|,|R|)]$.
In the balanced case \Cref{thm:main} then gives \eqref{eq:length}, and $a_*=k$ is equivalent to the displayed rank inequalities.
To prove \eqref{eq:minor} we first identify $W_a$ as a sum of nonnegative weights of submatrices, then find the largest order of a submatrix of positive weight.

\subsection{One matrix over the quaternions}\label{sec:quaternion}

For a finite conjugation-closed $\Omega$, form a matrix $T$ with one column group per left vertex and one row group per right vertex.
It is a direct sum, reordered by vertices, of the following copies of $T_u=T_u[R,L]$.
\begin{enumerate}
\item From each two-element orbit take $m_u$ copies at one member, over $\C$.
\item From a real-type fixed point take $m_u/2$ copies in a real basis.
\item From a quaternionic fixed point take $m_u$ copies over $\HH$, using the paired basis of \Cref{lem:root}.
\end{enumerate}
We regard all summands as matrices over $\HH$, acting on right vector spaces.
To fix conventions, the complex representation of a quaternion is
\[
 \sigma(a+b\mathbf j)=
       \begin{pmatrix}a& b\\-\bar b&\bar a\end{pmatrix},
           \qquad a,b\in\C,\quad \mathbf j^2=-1,\quad \mathbf j a=\bar a\mathbf j .
\]
It respects products and adjoints.
In paired bases, complex maps commuting with the antiunitary structure have precisely these two-by-two blocks, by multiplying out the commutation relation.
Elimination by invertible row and column operations reduces a rectangular quaternionic matrix to an identity block and zeros.
Thus its complex representation has twice its quaternionic rank.
The rank of a real or complex matrix is unchanged on extending scalars to $\HH$, by the same elimination over the smaller field.
Consequently
\begin{equation}\label{eq:qrank}
 \rank_{\HH} T[J,I]=\frac12\sum_{u\in\Omega}m_u\rank_{\C} T_u[J,I].
\end{equation}
Here $T[J,I]$ retains every coordinate of the indicated groups.
We may pad each empty group with one zero coordinate.

Set $K=\left(\begin{smallmatrix}0&T^*\\T&0\end{smallmatrix}\right)$.
For every quaternionic coordinate $x$ introduce a variable $y_x$ and let $D_y$ repeat it twice on the two complex positions of $\sigma(K)$.
The normalized polynomial square root
\[
                Q(y)=\det_{\C}(I+D_y\sigma(K))^{1/2}
\]
exists by \eqref{eq:pf} applied with one pair per coordinate.
It is multiaffine because its square has degree at most two in each variable.
Putting $y_x=z_i$ for all coordinates belonging to vertex $i$ gives $G_\Omega(z)$.
Indeed, the complex representation of an embedded complex Hermitian summand is the direct sum of that summand and its conjugate after reordering.
Their determinant polynomials agree, so the normalized square root recovers the original determinant.
For the quaternionic summands this is exactly the root used in \Cref{lem:root}.

\begin{lemma}[Minor weights]\label{lem:minors}
For finite $\Omega$, the coefficient $W_a^\Omega$ in \eqref{eq:minor} is
\begin{equation}\label{eq:weights}
       W_a^\Omega=\sum_{Z}\prod_{h=1}^a s_h(Z)^2 ,
\end{equation}
where $Z$ runs over invertible $a$-by-$a$ submatrices of $T$ selecting at most one coordinate from each row group and each column group.
The $s_h(Z)$ are the positive singular values of $\sigma(Z)$, counted with half their complex multiplicities.
The empty minor has weight one.
\end{lemma}
\begin{proof}
Choose $p$ column coordinates and $q$ row coordinates, giving a rectangular submatrix $Z$.
Set the other variables in $Q$ to zero and all selected variables to a common $x$.
Expansion along the identity rows followed by a Schur complement gives
\[
       \det_{\C}(I-x^2\sigma(Z)^*\sigma(Z))^{1/2}
               =\prod_{h=1}^{\rank_{\HH}Z}(1-x^2s_h^2).
\]
Each positive eigenspace of the Gram matrix has even complex dimension, since it is invariant under an antiunitary of square $-1$.
The sign of the root is fixed by its constant term.
By multiaffinity the coefficient of $x^{p+q}$ is the coefficient of the product of the selected coordinate variables.
It can be nonzero only for $p=q=\rank_{\HH}Z$, and then it is $(-1)^p\prod_h s_h^2$.
After identification within groups, a square-free vertex monomial chooses at most one coordinate per group.
In \eqref{eq:extract} the other $n-2p$ vertices give $(-t)^{n-2p}$ and the outside factor is $(-1)^n$.
This proves \eqref{eq:weights}.
For a complex submatrix the weight is $|\det Z|^2$.
\end{proof}

\subsection{Independent representatives}

We give a linear proof of the special case of the linking-system formula that is needed here.
For matrices over a field it is \cite[Theorem~2.5]{sch} with the two partition matroids.
Schrijver states the full transversal criterion explicitly on p.~45.
The proof below also works over a division ring.

\begin{lemma}[Partition constraints]\label{lem:matroid}
Let a finite matrix $T$ over a division ring have column groups $L$ and row groups $R$.
The maximum order of an invertible submatrix using distinct row groups and distinct column groups is
\[
   \min_{I\subseteq L,\,J\subseteq R}
   \big(|L\setminus I|+|R\setminus J|+\rank T[J,I]\big).
\]
\end{lemma}
\begin{proof}
We use the independent representatives formula of Rado and Perfect, as in \cite[Corollary~2.3a]{sch}.
For a list of $s$ finite sets of vectors the maximum number of sets from which one can choose independent representatives is
\begin{equation}\label{eq:rado}
       \min_{\mathcal U}\left(s-|\mathcal U|+
                       \dim\operatorname{span}\bigcup\mathcal U\right),
\end{equation}
over sublists with their multiplicities.
For clarity, if every union has rank at least its sublist size, we can represent the entire list.
Induct on the list size, the cases of zero or one set being immediate.
If a nonempty proper sublist is tight, first represent it, then pass to the quotient by its span.
The union condition for the remaining sets follows by adjoining the tight sublist.
If none is tight, take a nonzero vector from one set and quotient by its span.
The rank on every nonempty remaining sublist drops by at most one and previously had slack at least one.
For the partial version add the same set of $b$ new independent vectors to every set, in a complementary space, where $b$ is the maximum deficiency of union rank below sublist size.
The full version applies, and discarding the new vectors loses at most $b$ representatives.
Counting inside and outside any sublist gives the reverse bound in \eqref{eq:rado}.

Pad empty groups by zeros.
Let $b_j\ge1$ be the size of row group $j$ and $b=\sum_j b_j$.
In $[T\mid I_b]$ use one set of columns for each original column group, and $b_j-1$ copies of the set of identity columns in row group $j$.
There are $s=|L|+b-|R|$ sets.
In minimizing \eqref{eq:rado}, if a set of identity columns occurs we can include all its copies.
For original groups $I$ and identity groups $R\setminus J$ the union rank is
\[
              \sum_{j\notin J} b_j + \rank T[J,I]
\]
by projection off those identity columns.
A group with $b_j=1$ supplies no copy.
Allowing its identity column to be included formally without changing the sublist size can only increase union rank, so gives the same minimum.
It follows that the maximum in \eqref{eq:rado} is $b-|R|+a$, where $a$ is the minimum in the lemma.

A largest independent selection can meet all identity quotas.
If a quota is deficient, choose an identity column in its group unused as an identity representative.
Maximality forces this column into the span of the selection.
In its unique right-linear expansion some original column has nonzero coefficient, since distinct identity columns are independent.
Exchange that original column for the chosen identity column.
Iteration fills all quotas and leaves $a$ original columns.
Projecting off the selected identity columns leaves one row in each group and preserves independence of the original columns.
Elimination now selects $a$ of the remaining rows giving an invertible square submatrix.
Conversely, an admissible invertible minor of order $a'$ extends to an independent selection of size $b-|R|+a'$ by retaining its specified row in every used row group, any one row in each unused group, and adjoining all identity columns outside the retained rows.
This proves the assertion.
\end{proof}

\subsection{Infinite spectra and one independent side}

\begin{proof}[Completion of the proof of \Cref{thm:rank}]
Exhaust the spectrum by conjugation-closed finite sets, keeping the bases and choices of orbit representatives fixed.
The ranks in \eqref{eq:qrank} increase to $r(I,J)$.
There are finitely many pairs $I,J$ and the minimum in \eqref{eq:astar} is bounded by $\min(|L|,|R|)$.
Thus the truncated integer minima eventually equal $a_*$, including when some ranks diverge.
By \Cref{lem:matroid,lem:minors} these minima are the largest indices with nonzero $W_a^\Omega$.
Every old minor persists on adjoining summands.
The nonnegative sums increase and have finite limits by the coefficient convergence of \Cref{thm:stable}.
A positive term at $a_*$ therefore remains positive, and larger indices remain zero.
This proves \eqref{eq:minor} and completes the inertia argument following the theorem.
\end{proof}

\begin{corollary}\label{cor:half}
On $2k$ vertices let $L$ be an independent set of size $k$ with all its widths zero, and put $R=V\setminus L$.
The concentration, length formula and rank criterion of \Cref{thm:rank} still hold with only the cross blocks in $T_u$, regardless of the seams and widths within $R$.
\end{corollary}
\begin{proof}
The two tests on $L$ still force degree $k$.
In any nonzero cover there is no singleton in $L$, and each block contains at least as many vertices of $R$ as of $L$ because $L$ is independent.
Equality of the totals forces equality in each block.
Only cross pairs and alternating cycles remain, giving precisely the balanced zero-width cover sum.
\end{proof}

%% file: sections/08-extrema.tex
\section{Sharp comparisons at fixed energies}\label{sec:extrema}

The determinant with nonnegative entries $\sqrt{E_{ij}}$ off the diagonal agrees with the matching formula on forests.
For general graphs its negative off-diagonal counterpart gives an extremum.
We first determine how large a cycle contribution can be.

\subsection{The range of a single cycle}\label{sec:realization}

Put $W_{ii}=0$, $W_{ij}=\sqrt{E_{ij}}$ for $i\ne j$ and
$u_C=2\prod_{ij\in C}W_{ij}$.
Here and below the cycles under consideration are in the positive-energy graph.

\begin{lemma}\label{lem:sharp}
Every simple cycle of length at least three satisfies $|b(C)|\le u_C$.
At fixed edge energies and adjusted widths, every value in $[-u_C,u_C]$ is attainable for a specified cycle.
There are also choices attaining $b(C)=-u_C$ simultaneously for every cycle.
\end{lemma}
\begin{proof}
Group the spectrum as in \Cref{sec:quaternion}, with repetitions, now on every edge.
For an ordinary copy take $s(A)=\norm A_{\HS}$.
For a quaternionic copy keep its complex representation and take $s(A)=\norm A_{\HS}/\sqrt2$.
For each edge the sum of the squares of $s$ over these copies is its energy.
An ordinary copy contributes at most twice the product of the $s$'s on the cycle, by the trace bound and conjugate pairing.
For a quaternionic copy the largest eigenvalue of $A^*A$ has even multiplicity if positive, so $\norm A_{\op}\le s(A)$.
Use Hilbert--Schmidt norms on two factors and operator norms on all others to obtain the same bound, including the factor two.
Summing over copies and applying H\"older as in \eqref{eq:abs} proves the assertion.
This grouping keeps the constant independent of the cycle length.

Take a simple zero of the Riemann zeta function with positive ordinate $\gamma$.
Such zeros are exhibited by Platt~\cite[\S5 and Theorem~5.1]{platt}.
Use \Sone, Corollary~13.11, for the trivial representation, to obtain an effective seam of energy one supported spectrally on this conjugate pair.
Its positive-frequency entry has modulus one.
The balanced translation
\[
               p(t,g)\longmapsto e^{-s/2}p(t-s,g)
\]
multiplies that entry by $e^{is\gamma}$ and the other by its conjugate, as in \Sone, Example~13.12.
By translating and scaling separately on each edge we can assign the positive-frequency entry $W_{ij}e^{i\theta_{ij}}$, where $\theta_{ji}=-\theta_{ij}$.
Reset unary poles to preserve the prescribed widths.
The two masses of a seam need not stay fixed.
For each oriented traversal,
\begin{equation}\label{eq:gain}
                  b(C)=-u_C\cos\Big(\sum_{ij\in C}\theta_{ij}\Big).
\end{equation}
Varying one angle gives the asserted interval, and setting every angle to zero gives simultaneous lower endpoints.
\end{proof}

For the triangle with three unit energies and all widths $t$, these examples give
\[
        \F(t,t,t)=t^3-3t-2\cos(\theta_{12}+\theta_{23}-\theta_{13}).
\]
At $t=0$ the exact range is $[-2,2]$.
If all three thicknesses describe effective conditions \emph{subtracted} from a rectangle, insert their negatives in \eqref{eq:triangle}, which reverses the cubic correction.
For a connected graph with a unique cycle $C$, the correction to the matching sum is $b(C)$ times the matching sum on the complement of $C$, with unchanged widths.
For graphs with overlapping cycles, \eqref{eq:gain} need not allow independent choices of cycle angles.

\begin{example}[Two perfect matchings]\label{ex:phase}
The same realization applies to $T_\theta$ in \eqref{eq:four}, as shown in \Cref{fig:phase}.
Using only that conjugate pair, \Cref{lem:minors} gives
\[
       \F(t,t,t,t)=t^4-4t^2+2-2\cos\theta .
\]
One may move a fraction $v\in[0,1]$ of the energy of the bottom right entry to a second simple pair.
Take that entry to be $\sqrt{1-v}\,e^{i\theta}$ in the first matrix and $\sqrt v$ in the second, with the other three entries zero in the second matrix.
Superposition of the two isolated profiles realizes these packets.
Only the first matrix contributes to the cycle, so the constant is now $2-2\sqrt{1-v}\cos\theta$.
In particular any $v>0$ prevents vanishing at all phases.
\end{example}

\begin{figure}[tb]
\centering
\begin{tikzpicture}[>=Latex,font=\small]
 \begin{scope}[x=1.9cm,y=1.9cm]
  \node[anchor=south,text=ink] at (0,1.14) {$L$};
  \node[anchor=south,text=ink] at (1.45,1.14) {$R$};
  \foreach \k/\x/\y/\name in {a/0/1/1,b/0/0/2,c/1.45/1/3,d/1.45/0/4}
    \node[circle,draw=ink,fill=white,thick,minimum size=6.5mm] (\k) at (\x,\y) {$\name$};
  \draw[->,ink,thick] (a) -- node[above] {$1$} (c);
  \draw[->,ink,thick] (b) -- node[pos=.26,above left=-1pt] {$1$} (c);
  \draw[->,ink,thick] (a) -- node[pos=.74,below left=-1pt] {$1$} (d);
  \draw[->,claret,very thick] (b) -- node[below] {$e^{i\theta}$} (d);
 \end{scope}
 \begin{scope}[shift={(5,-.40)},x=1.02cm,y=.66cm]
  \foreach \y in {2,4}{\draw[black!20] (0,\y) -- (6.283,\y);}
  \draw[->] (0,0)--(6.78,0) node[right] {$\theta$};
  \draw[->] (0,0)--(0,4.59) node[left] {$\ell H^2$};
  \foreach \y in {0,2,4}{\draw (0,\y)--(-.06,\y) node[left] {$\y$};}
  \foreach \x/\t in {1.5708/{\pi/2},3.14159/{\pi},4.71239/{3\pi/2},6.28318/{2\pi}}{
     \draw (\x,0)--(\x,-.10) node[below] {$\t$};}
  \draw[claret,very thick,domain=0:6.28318,samples=85] plot (\x,{2-2*cos(\x r)});
  \draw[pine,thick,dashed,domain=0:6.28318,samples=85] plot (\x,{2-cos(\x r)});
  \fill[claret] (0,0) circle(1.8pt) (3.14159,4) circle(1.8pt) (6.28318,0) circle(1.8pt);
 \end{scope}
\end{tikzpicture}
\caption{Two parts of size two with unit energies and zero adjusted widths, in the arithmetic frame. Left, the positive-frequency entries for one conjugate pair. Right, the middle length as a function of phase. The solid curve uses that pair alone. The dashed curve moves three quarters of the energy on $24$ to a second pair, raising the minimum length to one.}
\label{fig:phase}
\end{figure}

\subsection{Determinants and extremal roots}

For a scalar vector $w$ put $D_w=\diag(w_i)$.
For a set $\mathcal C$ of pairwise vertex-disjoint cycles of length at least three let $U(\mathcal C)$ be the set of vertices they use.
An empty principal minor is one.

\begin{theorem}\label{thm:det}
For all real $w$,
\begin{equation}\label{eq:bound}
 \F(w)=\sum_{\mathcal C}
        \left(\prod_{C\in\mathcal C}(b(C)+u_C)\right)
        \det\big((D_w-W)[V\setminus U(\mathcal C)]\big).
\end{equation}
If $D_w-W\succeq0$, the minimum of $\F(w)$ at fixed energies and adjusted widths is $\det(D_w-W)$.
For $D_w-W\succ0$ a given packet family attains it exactly when every $b(C)=-u_C$.
\end{theorem}
\begin{proof}
The permutation expansion of $\det(D_w-W)$ uses the same singleton and pair weights as $\F$.
A long cycle gives $-u_C$, after combining the two directions.
Write its desired weight as $-u_C+(b(C)+u_C)$ and specify which disjoint cycles use the second summand.
Expansion on the remaining vertices gives \eqref{eq:bound}.
Every term is nonnegative in the stated region by \Cref{lem:sharp}, and the empty set gives the determinant.
For positive definiteness the term selecting a single cycle is strictly positive if that cycle has $b(C)>-u_C$.
Simultaneous attainability follows from \Cref{lem:sharp}.
\end{proof}

\begin{corollary}\label{cor:roots}
For any $w\in\R^V$ and $a_i>0$, the largest possible root and smallest possible root of $\F(w+ta)$, at fixed energies, are respectively
\[
 \lambda_{\max}\big(D_a^{-1/2}(W-D_w)D_a^{-1/2}\big),\qquad
 \lambda_{\min}\big(D_a^{-1/2}(-W-D_w)D_a^{-1/2}\big).
\]
For a connected graph the upper endpoint is a root precisely when $b(C)=-u_C$ for all long cycles.
\end{corollary}
\begin{proof}
Above the first value, $D_w+tD_a-W$ is positive definite and \eqref{eq:bound} gives strict positivity.
The positive real single-frequency choices give the determinant itself.
For the lower endpoint apply the upper bound to $(-1)^n\F(-x)$ along $x=-w+sa$.
Its cycle weights are $(-1)^{|C|}b(C)$, realized by negating all seam packets and resetting the widths.
This gives the stated bound, attained with the negative real single-frequency choices.

At the upper endpoint the matrix $D_w+tD_a-W$ is positive semidefinite and singular.
For a real null vector, taking entrywise absolute values cannot increase the quadratic form, so the absolute value vector also lies in the kernel.
Any zero entry of a nonnegative null vector forces all its neighbors to vanish.
By connectedness a nonzero null vector therefore has no zero entry.
A singular proper principal submatrix would give a nonzero vector of zero quadratic form by extending by zero.
Thus every proper principal minor is positive and the one-cycle terms in \eqref{eq:bound} give the claimed equivalence.
\end{proof}

\subsection{All moments and a two-order equality test}\label{sec:moments}

The signs of the coefficients needed below also follow from the repulsive lattice gas expansion of Scott and Sokal~\cite[Proposition~2.8, (2.29)]{gas}.
Take the intersection graph of the nonsingleton blocks, with activities $-c_B z^{|B|}$ as defined below.
Its independent sets are precisely the disjoint collections of blocks.
We give a deletion proof which singles out the monomials that force equality.

\begin{theorem}\label{thm:moments}
Let $\xi_1,\ldots,\xi_n$ be the roots of $\F(t,\ldots,t)$ with multiplicity.
For every integer $h\ge1$,
\begin{equation}\label{eq:moments}
            \left|\sum_{j=1}^n \xi_j^h\right|\le\tr W^h .
\end{equation}
The positive real choices of \Cref{lem:sharp} attain all bounds simultaneously.
If $n\ge2$, equality at both $h=n-1$ and $h=n$ holds exactly when a single $\epsilon\in\{1,-1\}$ satisfies
\begin{equation}\label{eq:sign}
                      b(C)=-\epsilon^{|C|}u_C
                   \qquad\text{for every long cycle }C .
\end{equation}
In that case equality holds at every order.
\end{theorem}
\begin{proof}
For an edge $B=ij$ put $c_B=W_{ij}^2$, and for a long cycle put $c_C=-b(C)$.
Let $|B|$ denote the number of vertices of the block.
For $i\in U\subseteq V$ form the series at $z=0$
\[
    P_U(z)=z^{|U|}\F_U(1/z,\ldots,1/z),\qquad
    R_{U,i}(z)=\frac{P_{U\setminus\{i\}}(z)}{P_U(z)} .
\]
The constant terms are one.
Use the block containing $i$ to expand $P_U$, then divide by $P_{U\setminus\{i\}}$.
This gives
\begin{equation}\label{eq:series}
 R_{U,i}=\left(1-\sum_{\substack{B:\ i\in V(B)\subseteq U\\ |B|\ge2}}
          c_B z^{|B|}\frac{P_{U\setminus V(B)}}{P_{U\setminus\{i\}}}\right)^{-1}.
\end{equation}
Deleting the vertices of $V(B)\setminus\{i\}$ one at a time writes each inner ratio as a product of ratios on smaller sets.
Expanding the outer geometric series and inducting on $|U|$ proves that every coefficient of $R_{U,i}$ is a polynomial with nonnegative coefficients in the formal $c_B$.

With $f(t)=\F(t,\ldots,t)$, the deletion derivative identity yields
\begin{equation}\label{eq:momentid}
      \sum_{i\in V} R_{V,i}(z)
       =\left.\frac{t f'(t)}{f(t)}\right|_{t=1/z}
       =\sum_{j=1}^n\frac{1}{1-\xi_j z}.
\end{equation}
Replace $c_C$ by $u_C$ for all long cycles.
Now $f(t)=\det(tI-W)$ and the coefficient of $z^h$ in \eqref{eq:momentid} is $\tr W^h$.
Coefficient nonnegativity and \Cref{lem:sharp} prove \eqref{eq:moments}.

For a long cycle $C$ and an edge $e$ on it choose $i\in e$.
For every $q\ge0$ the monomial $c_C c_e^q$ occurs with positive coefficient at order $|C|+2q$.
In \eqref{eq:series} select $C$ once and $e$ exactly $q$ times in the outer expansion, and use the constant term of each inner ratio.
One of $n-1,n$ has this order for some $q$.
Equality of the absolute power sum with its majorant forces every monomial with positive majorant to attain its full magnitude and all such monomials at that order to have the same sign.
The even order contains the positive pure edge term $c_e^{h/2}$ whenever there is an edge.
Thus every even cycle has $c_C=u_C$.
The odd order tests all odd cycles at once and forces a common sign for their $c_C$, with magnitude $u_C$.
If no odd cycle occurs either sign works, and for forests the condition is empty.
Conversely \eqref{eq:sign} gives $f(t)=\det(tI-\epsilon W)$ by expansion.
This gives equality at all orders.
\end{proof}

In particular $\sum_j\xi_j=0$ and $\sum_j\xi_j^2=2\sum_{i<j}E_{ij}$ by the first two lower coefficients of the monic polynomial.
The third power sum is $-3\sum_{|C|=3}b(C)$, by the same coefficient comparison or \eqref{eq:series}.
Thus the third power sum is the first that can depend on relative phases, through the triangle corrections.

%% file: sections/09-conclusion.tex
\section{Further questions}\label{sec:end}

On three zero-width axes with a triangle of nonnull seams the singleton tests allow degrees one and two.
Even the exact value of the Euler characteristic gives only the difference of their lengths.
It would be useful to find a spectral criterion distinguishing acyclicity from cancellation of equal positive lengths in this case.
In contrast, on an independent half of zero width the two inertia bounds already coincide, which is what makes the minor expansion a length formula.

A second question concerns simultaneous cycle weights.
The scalar realization \eqref{eq:gain} imposes relations among phases of cycles sharing paths.
For a given graph and prescribed energies, which tuples of weights are attainable by arbitrary packets?
The two-order test determines a particular extremal case of this question.
It does not characterize the interior of the attainable set.

\paragraph{AI assistance and verification.}
OpenAI models, including Codex, were used in developing and checking the arguments, comparing them with the cited texts, drafting this manuscript and writing the finite checks.
The present manuscript was self-reviewed with AI assistance.
The arithmetic inputs are cited from the specified preprints. Their full proofs have not been independently rederived here.
Local Lean calculations during development treated three finite-difference identities, a quotient bound and an abstract implication from one-sided bounds and tail hypotheses.
The accompanying Lean file checks the order argument in \Cref{sec:guards}, retaining all common images in both denominators.
The Python scripts test finite matrix and coefficient identities.
These checks do not formalize the frame, interpolation, local cost estimates or the graph theorem.
This preprint has not undergone external peer review.

%% file: sections/a-forest.tex
\section{The forest cases with inactive axes}\label{app:forest}

We prove \Cref{prop:tree} under the outer induction hypothesis of \Cref{sec:reduction}.
The forest theorem of \Sone{} is for a frame, whereas we have only proved specific properties of $Y$.
We give the two-axis argument explicitly, then split a larger tree across an edge omitted by its perfect matching.
All changes are made in the original frame.

\subsection{Two active axes}

Write $p$ for the only active seam and
\[
        R(p)=\chi_Y-\lambda_Y(w_1w_2-E(p)).
\]
By \Cref{lem:delete} this is a function of $p$ alone for the fixed inactive data.
For every representative $f$ of $\alpha(p)$ we have
\begin{equation}\label{eq:quadratic}
                       |R(p)|\le C\norm f_{\eta,k}^2 .
\end{equation}
In fact at both widths zero, the singleton tests in \Cref{lem:inertia} leave only degree one with possibly positive length.
Thus $R(p)\le\lambda_Y E(p)$.
Set the two widths instead to an allowance $(a_1,a_2)$ from \eqref{eq:allow}.
Only degree zero can have positive length, so $R(p)\ge-\lambda_Y a_1a_2$.
Together with \eqref{eq:l2} this proves the bound, including when $\lambda_Y=0$.

For compact effective $a,c$ separated in time, \Cref{prop:path} with $h=1$ gives
$\Delta_a\Delta_c R(p)\le0$.
We adapt the completion argument of \Sone, \S13.5.
Unlike the cycle step, $a$ and $c$ now both alter the packet that must become small.
Take three effective seams $U,V',W'$ with packets
\[
             \alpha(p),\qquad -\alpha(p+a),\qquad -\alpha(c)
\]
on mutually separated supports to the right of both increments.
Truncate them as before.
Starting at $p-U_N$ take three horizontal steps $U_N,a,V'_N$ and two vertical steps $c,W'_N$.
Every cell has nonpositive mixed difference by separation, and the cell in the first row and second column has base $p$.
Summing gives
\[
 \Delta_{U_N+a+V'_N}\Delta_{c+W'_N}R(p-U_N)
            \ \le\ \Delta_a\Delta_c R(p)\ \le\ 0.
\]
The bottom outside packets are represented by the balanced tails of $U$ and $-V'$, respectively.
Passing to the top adds the balanced tail of $-W'$ to both.
By \eqref{eq:quadratic} the four outside values tend to zero, so each desired mixed difference vanishes.

For $m\ge2$ take $m$ effective seams $U_j$ of packet $-\alpha(p)/m$ with pairwise separated time supports.
Set $Z_N=p+\sum_j U_{j,N}$.
On the cube generated by these truncations, the first difference along any one coordinate is unchanged by increasing any other.
Summing the first differences gives
\[
       R(p)=\sum_{j=1}^m R(Z_N-U_{j,N})-(m-1)R(Z_N).
\]
For fixed $m$ the packet of $Z_N$ has a representative tending to zero.
That of $Z_N-U_{j,N}$ is represented by $f_p/m$ minus the sum of the other discarded balanced tails.
Let $N\to\infty$ in the bounds \eqref{eq:quadratic} to obtain
$|R(p)|\le C\norm{f_p}_{\eta,k}^2/m$.
The constant is independent of the auxiliary supports and $m$.
Thus $R=0$.

\subsection{An increase away from a zero-width independent set}

We need the following length version of the argument in \Sone, Lemma~13.18, with both kinds of inactive axes.

\begin{lemma}\label{lem:off}
Let $d=2k$ and suppose $Q\subset A$ consists of $k$ zero-width vertices with all internal packets null.
For a change of a seam between two vertices outside $Q$ in $A$, with the pole data fixed, $\chi_Y$ is unchanged.
\end{lemma}
\begin{proof}
It suffices to treat an effective one-sided increase $E$ oriented from $i$ to $j$ with relative time bounded above.
Indeed, split any effective increase as in \Cref{lem:mono} and compare signed seams through a common smooth majorant as in \Cref{lem:delete}.
At the increased top $D'$ consider the comparison cone
$K_{\mathcal P_S,E}\RR(D')$.
We show its cohomology has length zero in every degree.

Choose two distinct chart places, denoted by $l,r$.
For a uniform pin $P_\alpha$ on $i$ at $\alpha=l,r$, \Sone, Lemma~11.19, gives a uniform guard $G_\alpha$ on $j$ at that place.
The pair $E,P_\alpha$ is a contact, hence regular by Definition~11.7(2) and Lemma~11.16 there.
Put $d_\alpha=G_\alpha-P_\alpha$.
By \Sone, Lemma~11.21, a lower degree bound $b$ on a slot containing $E$ follows from bounds $b,b,b-1$ at the three tops
\[
               D'+d_l,\qquad D'+d_r,\qquad D'+d_l+d_r .
\]
For an upper bound $b$ reverse the changes and use $b,b,b+1$.
The hypotheses on the diagram in that lemma follow from the Chinese remainder rule and wide concentration (\Sone, Proposition~11.14).
The lemma allows all the additional cuts in $\mathcal P_S$.

First make the widths on $Q$ strictly negative at arbitrarily small cost in cohomology lengths of the comparison cone, using the boundary argument of \Cref{lem:inertia}.
They are the same at both $E$-corners.
On $Q\cup\{i\}$, allowances within $Q$ are zero and the entries on $Q$ of pairs to $i$ can be taken small enough to fit.
Each of the two pins at $i$ can be chosen so large that after either transfer, or both, the lower test counts these $k+1$ vertices at both corners.
The increases at $j$ are immaterial since it is omitted.
By strict lower inertia for $Y$, each $E$-corner then has degrees at least $k+1$.
Taking the $E$-slot gives a lower bound $k$ at all three tops.
Transfer yields the same bound at the modified original twist.
Let the length cost tend to zero to conclude zero length below $k$ at $D'$.

Starting again at $D'$, make the $Q$-widths strictly positive at arbitrarily small cost.
Reverse the transfers, choosing the pins large enough to count $Q\cup\{i\}$ in the strict upper test.
The $Z$-widths retain their margins and their seams to the counted active set remain null.
Each $E$-corner has upper bound $2k-(k+1)=k-1$ and the slot does not increase it.
Transfer gives the upper bound $k-1$ before transfer, and the boundary limit gives zero length above $k-1$ at $D'$.
These two length assertions cover every degree.
By \eqref{eq:slot} the Euler difference is zero.
\end{proof}

\subsection{Larger trees}

\begin{proof}[Completion of the proof of \Cref{prop:tree}]
Suppose $d\ge3$.
Set all active widths to zero by \Cref{lem:delete}.
If the tree has no perfect matching it has an independent set of size greater than $d/2$.
For completeness, unequal bipartition sizes suffice.
For equal sizes start at all unmatched left vertices of a maximum matching and follow unmatched edges to the right and matched edges back.
No unmatched right vertex is reached, since reversing such a path would enlarge the matching.
The reached left set has more vertices than the reached right set, which contains all its neighbors.
Take the reached left vertices together with the unreached right vertices.
Both inertia tests on this independent set apply, so every cohomology length is zero.
The cover sum is zero as well.

Otherwise the perfect matching is unique, since a symmetric difference of two would contain a cycle.
Write $d=2k\ge4$ and choose an edge $ij$ outside the matching.
Deleting it leaves two trees with perfect matchings.
In each choose the bipartition class avoiding the endpoint of $ij$ in that tree.
Together these give an independent set $Q$ of size $k$ avoiding $i,j$.
By \Cref{lem:off} we may set the seam on $ij$ to zero without changing $\chi_Y$.
Only the two widths outside $Q$ at $i,j$ may change.
Every vertex of $Q$ must be paired to a vertex outside $Q$ in a nonzero cover, because neither graph contains a cycle and $Q$ has zero widths.
This uses up the entire complement.
Thus the cover sum is unchanged as well.
The disconnected calculation in \Cref{sec:connected}, using only the induction on $d$, proves the result.
\end{proof}

%% file: refs.bib
@misc{artin,
  author = {{OpenAI}},
  title = {{Artin} holomorphy and positive interpolation},
  howpublished = {\href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/preprints/Artin-holomorphy-and-positive-interpolation-December-25-2026/paper.pdf}{OpenAI Math Release, preprint}},
  year = {2026},
  note = {December 25 edition, commit \texttt{0364b3e06d1c}}
}

@misc{sac,
  author = {{OpenAI}},
  title = {Synthetic arithmetic cohomology {I}. {Construction} and {Riemann--Roch}},
  howpublished = {\href{https://github.com/openai/math/blob/0364b3e06d1c3b91010358658966a9ae79491f15/preprints/Synthetic-arithmetic-cohomology-I-Construction-and-Riemann-Roch-December-25-2026/paper.pdf}{OpenAI Math Release, preprint}},
  year = {2026},
  note = {December 25 edition, commit \texttt{0364b3e06d1c}. Cited as S1}
}

@misc{bra,
  author = {Petter Br{\"a}nd{\'e}n},
  title = {Polynomials with the half-plane property and matroid theory},
  year = {2007},
  howpublished = {\href{https://arxiv.org/abs/math/0605678v4}{arXiv:math/0605678v4}}
}

@misc{cosw,
  author = {Young-Bin Choe and James G. Oxley and Alan D. Sokal and David G. Wagner},
  title = {Homogeneous multivariate polynomials with the half-plane property},
  year = {2002},
  howpublished = {\href{https://arxiv.org/abs/math/0202034v2}{arXiv:math/0202034v2}}
}

@article{kl20,
  author = {Adrien Kassel and Thierry L{\'e}vy},
  title = {A colourful path to matrix-tree theorems},
  journal = {Algebraic Combinatorics},
  year = {2020},
  volume = {3},
  number = {2},
  pages = {471--482},
  note = {\href{https://doi.org/10.5802/alco.100}{doi:10.5802/alco.100}}
}

@article{kl22,
  author = {Adrien Kassel and Thierry L{\'e}vy},
  title = {Determinantal probability measures on {Grassmannians}},
  journal = {Annales de l'Institut Henri Poincar{\'e} D},
  year = {2022},
  volume = {9},
  pages = {659--732},
  note = {\href{https://doi.org/10.4171/AIHPD/152}{doi:10.4171/AIHPD/152}}
}

@misc{mo,
  author = {Sidhanth Mohanty and Ryan O'Donnell},
  title = {{$X$-Ramanujan} graphs},
  year = {2019},
  howpublished = {\href{https://arxiv.org/abs/1904.03500v2}{arXiv:1904.03500v2}}
}

@article{platt,
  author = {David J. Platt},
  title = {Isolating some non-trivial zeros of zeta},
  year = {2017},
  journal = {Mathematics of Computation},
  volume = {86},
  number = {307},
  pages = {2449--2467},
  note = {doi:10.1090/mcom/3198. Numbering from the \href{https://research-information.bris.ac.uk/ws/files/78836669/platt_zeta_submitted.pdf}{accepted manuscript}}
}

@article{que,
  author = {Jacques Queyrut},
  title = {Sur l'{\'e}quation fonctionnelle des s{\'e}ries {$L$} d'{Artin} pour des caract{\`e}res r{\'e}els},
  year = {1974},
  journal = {M{\'e}moires de la Soci{\'e}t{\'e} Math{\'e}matique de France},
  volume = {37},
  pages = {133--135},
  note = {\href{https://www.numdam.org/item/MSMF_1974__37__133_0/}{Numdam}}
}

@misc{sam,
  author = {Aniruddha Samanta and M. Rajesh Kannan},
  title = {Bounds and extremal graphs for the energy of complex unit gain graphs},
  year = {2023},
  howpublished = {\href{https://arxiv.org/abs/2312.17152v1}{arXiv:2312.17152v1}}
}

@book{sch,
  author = {A. Schrijver},
  title = {Matroids and Linking Systems},
  series = {Mathematical Centre Tracts},
  volume = {88},
  publisher = {Mathematisch Centrum},
  address = {Amsterdam},
  year = {1978},
  note = {\href{https://ir.cwi.nl/pub/13108/13108D.pdf}{CWI digital edition}}
}

@misc{gas,
  author = {Alexander D. Scott and Alan D. Sokal},
  title = {The repulsive lattice gas, the independent-set polynomial, and the {Lov{\'a}sz} local lemma},
  year = {2004},
  howpublished = {\href{https://arxiv.org/abs/cond-mat/0309352v2}{arXiv:cond-mat/0309352v2}}
}

@misc{moore,
  author = {Alexander D. Scott and Alan D. Sokal},
  title = {Complete monotonicity for inverse powers of some combinatorially defined polynomials},
  year = {2013},
  howpublished = {\href{https://people.maths.ox.ac.uk/scott/Papers/compmono.pdf}{Expanded version with Appendices A and B}},
  note = {Revised November 10}
}

@misc{sav,
  author = {S. M. Sadegh {Tabatabaei Yazdi} and Serap A. Savari},
  title = {A combinatorial study of linear deterministic relay networks},
  year = {2009},
  howpublished = {\href{https://arxiv.org/abs/0904.2401v1}{arXiv:0904.2401v1}}
}

@misc{wag,
  author = {David G. Wagner},
  title = {Multivariate stable polynomials: theory and applications},
  year = {2009},
  howpublished = {\href{https://arxiv.org/abs/0911.3569v1}{arXiv:0911.3569v1}}
}

@misc{xu,
  author = {Zhiqiang Xu and Zili Xu and Ziheng Zhu},
  title = {Improved bounds in {Weaver}'s {$\mathrm{KS}_r$} conjecture for high rank positive semidefinite matrices},
  year = {2021},
  howpublished = {\href{https://arxiv.org/abs/2106.09205v1}{arXiv:2106.09205v1}}
}
